\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{mathpazo,microtype}
\usepackage[a4paper,left=25mm,right=25mm,top=25mm,bottom=24mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage{enumitem,fancyhdr,titlesec,needspace}
\usepackage[bookmarksnumbered=true,hidelinks]{hyperref}
\hypersetup{pdftitle={Periodic profiles for nonautonomous Caputo equations},
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Stability, spectral criteria and periodic forcing in Hilbert space},
  pdfkeywords={Caputo equation, periodic forcing, asymptotic periodicity, spectral stability, Volterra equation}}
\titleformat{\section}{\large\bfseries}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .55ex minus .3ex}{1.05ex}
\titlespacing*{\subsection}{0pt}{2.0ex plus .4ex minus .25ex}{.7ex}
\newtheoremstyle{statement}{1.2ex plus .2ex}{1.1ex plus .2ex}{\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{descriptive}{1.2ex plus .2ex}{1.1ex plus .2ex}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{descriptive}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{counterex}[theorem]{Counterexample}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,topsep=.4ex,itemsep=.35ex,parsep=0pt}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\Dcap}{{}^{C}\!D_{0+}^{\alpha}}
\newcommand{\Dc}{D_+^\alpha}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\LL}{\mathcal L}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\sa}{s_\alpha}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\prf}[2]{\begin{proof}[Proof of #1~\ref{#2}]}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\order}[2]{\texorpdfstring{#1}{#2}}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{5\baselineskip}}
\newcommand{\protectstatement}[1]{\AddToHook{env/#1/before}{\Needspace{4\baselineskip}}}
\protectstatement{theorem}\protectstatement{corollary}\protectstatement{lemma}
\protectstatement{definition}\protectstatement{example}\protectstatement{counterex}

\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{.6em}
{\fontsize{19}{23}\selectfont\bfseries Periodic profiles for\\nonautonomous Caputo equations\par}
\medskip
{\large Daniel Kmita\textsuperscript{a}\qquad Carlos Lizama\textsuperscript{b}\par}
\smallskip
{\small \textsuperscript{a}Departamento de Matem\'atica, Universidade Federal de Santa Catarina\\
Campus Trindade, 88040-900 Florian\'opolis, SC, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\par}
\smallskip
{\small \textsuperscript{b}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile\\
Las Sophoras 165, Estaci\'on Central, Santiago, Chile\\
\href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}
\vspace{.7em}
\begin{list}{}{\setlength{\leftmargin}{1.25em}\setlength{\rightmargin}{1.25em}}
\item[]\small
\textbf{Abstract.}
We study stability and convergence to periodic profiles for nonautonomous Caputo equations on the half-line. For \(1<\alpha<2\), let \(B=B^*\ge\mu I>0\) on a Hilbert space. Every mild solution for \(-B+C(t)\) decays at rate \(O(t^{1-\alpha})\) if \(\sup_{t\ge0}\|C(t)\|<\mu\sin(\pi\alpha/2)\). Both the rate and the uniform radius are sharp. A periodic self-adjoint perturbation attains the radius and prevents decay. Without a spectral gap, two relative perturbation bounds yield necessary and sufficient conditions on the low-frequency spectral mass of the initial velocity for boundedness and for convergence. For \(0<\alpha<1\), coercivity of an averaged resolvent yields strong convergence even when the instantaneous kernels move. With periodic forcing, strict dissipativity gives a common periodic profile and a Mittag--Leffler error bound for existing global integral solutions. With a spectral gap and a fixed kernel, the projected mean force determines boundedness below order one. Between orders one and two, a bound on form variation gives a criterion involving also the projected first moment and initial velocity. At every noninteger order, repetition on a tail with a common period of the coefficients and forcing implies equilibrium on the whole half-line.

\smallskip
\textbf{2020 Mathematics Subject Classification.} 34A08, 34C25, 35B40.

\smallskip
\textbf{Keywords.} Caputo equation, periodic forcing, spectral stability, Volterra equation, asymptotic periodicity.
\end{list}

\section{Introduction}
We study the initial-value problem
\begin{equation}\label{eq:caputo}
   \Dcap u(t)=A(t)u(t)+f(t),\qquad t>0,\quad \alpha>0,
\end{equation}
where \(A(t)\) is a closed, densely defined operator. Suppose that \(A(t+T)=A(t)\), including equality of domains, and that \(f(t+T)=f(t)\). After one period the coefficients return to their initial values, but the Caputo derivative still contains the history of \(u\) on \([0,T]\). What periodic behavior can the coefficients transmit to the solution? We distinguish exact repetition, repetition beginning after a finite time, and convergence in norm to a continuous \(T\)-periodic profile. A fourth property, \(S\)-asymptotic \(T\)-periodicity, requires boundedness and \(\|u(t+T)-u(t)\|\to0\) \cite{henriquez}. A profile requires the translates \(u(nT+\cdot)\) to converge uniformly on \([0,T]\). Vanishing increments only control the difference between consecutive translates.

Tavazoei and Haeri \cite{tavazoei} excluded nonconstant exactly periodic orbits in autonomous Caputo systems. Kaslik and Sivasundaram \cite[Corollary~2]{kaslik} considered finite-dimensional nonlinear systems with a \(T\)-periodic right-hand side. For positive noninteger component orders they excluded nonconstant, sufficiently smooth \(kT\)-periodic solutions for every positive integer \(k\). Zhang and Chen \cite[Theorem~3]{zhangchen} examined the homogeneous linear system with a periodic matrix. Their Laplace-transform argument, written for \(0<\alpha<1\), rules out a nonconstant state vector repeating with the period of the matrix. These results concern repetition from the initial time. Theorem~\ref{th:rigid} allows the coefficients, the forcing and the solution to start repeating only on a tail. At every positive noninteger order, that tail already forces a Banach-valued integral solution to be a common equilibrium from time zero. This conclusion also follows from the polynomial-tail lemma of Bourdin and Ferreira \cite[Lemma~A.2]{bourdin}. The lower terminal matters here. For \(0<\alpha<1\), Haacker et al.\ \cite{haacker} studied periodic matrix equations obtained by linearizing about an exactly periodic motion in a Liouville--Weyl model with history extending to \(-\infty\).

For \(0<\alpha<1\), a time-periodic coefficient also occurs in the semilinear theory. Ren, Wang and Fe\v{c}kan \cite{renwang} obtained bounded mild solutions with vanishing period increments for perturbations of a fixed generator. In the exponentially stable case their contraction condition applies to \(F(t,x)=C(t)x\) when \(C\) is periodic and sufficiently small \cite[Theorem~7 and Corollary~1]{feckan}. Thus it already covers some families \(A(t)=A_0+C(t)\). Luong et al.\ \cite{luong} obtained spectral criteria for the increment property with a fixed operator and \(0<\alpha\le1\). For the homogeneous Hilbert-space equation, Theorem~\ref{th:incr} gives \(\|u(t+T)-u(t)\|=O(t^{\alpha-1})\) for every global integral solution of a periodic dissipative family. The estimate depends only on \(\alpha\), \(T\) and the size of the initial datum.

A stronger conclusion is known for dissipative matrices. For \(0<\alpha\le1\), Gallegos and Duarte-Mermoud \cite[Theorem~4 and Example~6]{gallegos} proved convergence to zero when a continuously differentiable periodic matrix is nonpositive throughout the period and strictly negative at some instant. Their subsequent work treats excitation for rank-one coefficients \(-w(t)w(t)^*\) \cite{gradient}. For \(0<\alpha<1\), Theorem~\ref{th:avg} treats possibly unbounded nonpositive self-adjoint families with strongly continuous resolvents \((I-A(t))^{-1}\). It suffices that the period average of \(I-(I-A(t))^{-1}\) be coercive on \(K^\perp\), where \(K=\bigcap_{0\le s\le T}\ker A(s)\). Every global integral solution then converges to \(P_Kx_0\), where \(x_0\) is the initial datum. For instance, in the plane the negative of a rotating rank-one projection gives this convergence although the instantaneous operator has a zero eigenvalue at every time.

Periodic forcing can produce a nonconstant profile. Burton and Zhang \cite{burton} obtained a limiting periodic response in a scalar fractional equation and showed that it persists under specified perturbations of the damping and forcing. Chen and Chen \cite{chenchen} distinguished two conclusions for fractional neural networks with periodic input. A contraction yields an \(S\)-asymptotically periodic trajectory, and a separate stability estimate gives attraction of all trajectories to one periodic function, which need not solve the initial-value problem. For \(0<\alpha<1\), Theorem~\ref{th:forcedlow} gives a common profile for a strictly dissipative periodic Hilbert-space family whenever a global integral solution exists. The error is bounded by a multiple of \(E_\alpha(-\mu t^\alpha)\). For nonpositive self-adjoint operators with a spectral gap off a fixed kernel \(K\), Theorem~\ref{th:classlow} proves that a global integral solution is bounded exactly when the mean force has zero projection onto \(K\). In that case the solution converges to a periodic profile.

For \(1<\alpha<2\), Zhang and Li \cite[Theorems~3.3 and~4.4]{zhangli} obtained the decay order \(t^{1-\alpha}\) for constant matrices with \(|\arg\lambda|>\pi\alpha/2\) throughout their spectrum. They also proved asymptotic stability under a time-dependent perturbation decaying as \(O(t^\gamma)\), \(-1<\gamma<1-\alpha\). The decay hypothesis on the perturbation excludes a nonzero periodic coefficient \(C(t)\) in \(A(t)=A_0+C(t)\). For constant matrix uncertainty about \(-\mu I\), the robust stability bound of Ma et al.\ \cite[Theorem~3.2]{ma} specializes to \(\mu\sin(\pi\alpha/2)\). Theorem~\ref{th:sharp} establishes this bound as the sharp uniform radius about a possibly unbounded \(-B\), \(B=B^*\ge\mu I>0\), for norm-continuous time-dependent perturbations. Below the radius every mild solution retains the optimal general rate \(O(t^{1-\alpha})\). At the radius a periodic self-adjoint perturbation already prevents decay. A related example has fixed strictly negative instantaneous spectrum and an unbounded trajectory (Counterexample~\ref{ex:rotate}).

Even when the force has mean zero, its phase can matter for \(1<\alpha<2\). Area, Losada and Nieto \cite[Remark~6 in the preprint]{area} observed that \(I^\alpha\cos\) is bounded whereas \(I^\alpha\sin\) is unbounded. For a gapped self-adjoint family with controlled variation of its energy form, Theorems~\ref{th:form} and~\ref{th:class} identify the contribution of the common kernel. With periodic forcing, a profile exists for an integral solution exactly when the projections onto \(K\) of the initial velocity coefficient \(x_1\), \(\int_0^T f(s)\dd s\) and \(\int_0^T s f(s)\dd s\) all vanish. Counterexample~\ref{ex:res} shows where this criterion breaks down. A periodic force satisfying both moment conditions can excite a resonant mode at \(\alpha=2\) and an unstable mode for \(\alpha>2\).

If the spectrum reaches zero without a gap in the range \(1<\alpha<2\), \(x_1\) can distinguish the two asymptotic notions even when \(f=0\). Theorem~\ref{th:lowmass} makes this precise under two relative perturbation bounds. Write \(L=-A(0)\) and \(F(r)=\|\ind_{[0,r]}(L)x_1\|^2\). As \(r\downarrow0\), the condition \(F(r)=O(r^{2/\alpha})\) characterizes \(S\)-asymptotic periodicity, while \(F(r)=o(r^{2/\alpha})\) characterizes convergence to a periodic profile. A noncommuting periodic family realizes the borderline \(F(r)=r^{2/\alpha}\).

\subsection*{Proof outline}\addcontentsline{toc}{subsection}{Proof outline}
Write \(u=P_x+I^\alpha F\), where \(P_x\) is the polynomial of initial data and \(F(t)=A(t)u(t)+f(t)\). If \(u\) repeats on a tail with the period of the coefficients, then \(F\) repeats there as well. Summing the Laplace integral over successive periods makes both transforms meromorphic near zero. On the positive real axis they satisfy \(\widehat F(z)=z^\alpha(\widehat u(z)-\widehat P_x(z))\). After applying any continuous linear functional, a nonzero meromorphic germ has integer order at zero. Multiplication by \(z^\alpha\) changes that order by a noninteger, so the identity forces \(\widehat F=0\). What remains is an eventually periodic polynomial, hence a constant (Lemma~\ref{lem:branch}).

For \(0<\alpha<1\), consider first the homogeneous problem with moving kernels. Write \(K=\bigcap_t\ker A(t)\), \(Q(t)=I-(I-A(t))^{-1}\), and \(v(t)=u(t)-P_Kx_0\). The projected component \(P_Ku=P_Kx_0\) is constant. The energy inequality of Lemma~\ref{lem:energy} controls both the dissipation \(\langle Q(t)v(t),v(t)\rangle\) and the variation of \(v\) over the preceding period. Choose times \(t_n\) along which \(\|v(t_n)\|^2\) tends to its limit superior \(L_0\). Positivity of the scalar relaxation kernel forces both losses to vanish on \(I_n=[t_n-2T,t_n-T]\), while the mean energy there tends to \(L_0\). If \(y_n\) is the mean of \(v\) on \(I_n\), the variance identity \eqref{eq:variance} now gives
\[
   \frac1T\int_{I_n}\|v(s)-y_n\|^2\dd s\longrightarrow0,\qquad
   \|y_n\|^2\longrightarrow L_0,\qquad
   \langle\bar Qy_n,y_n\rangle\longrightarrow0 .
\]
Each \(y_n\) lies in \(K^\perp\). Coercivity of \(\bar Q\) forces \(L_0=0\), proving Theorem~\ref{th:avg} in the coercive case. The same argument identifies any periodic profile even without coercivity. The limiting period has zero variance. Its constant component in \(K^\perp\) lies in \(\ker\bar Q=K\), hence vanishes.

For \(1<\alpha<2\), put \(s_\alpha=\sin(\pi\alpha/2)\) and start with \(A(t)=-B+C(t)\), \(B=B^*\ge\mu I>0\). The constant in Theorem~\ref{th:sharp} comes from a scalar minimization,
\[
       \inf_{\xi\in\R}|(\ii\xi)^\alpha+\lambda|=\lambda s_\alpha
       \qquad(\lambda>0).
\]
The spectral theorem and Plancherel's identity bound the causal convolution with symbol \(((\ii\xi)^\alpha+B)^{-1}\) by \(1/(\mu s_\alpha)\) on \(L^2\). Lemma~\ref{lem:mult} localizes this estimate at the observation time \(t\) using the weight \((1+|t-s|/R)^{-1}\). The commutator tends to zero in the weighted estimate as \(R\) grows. Below the threshold the localized norm of the free trajectory then gives the pointwise rate \(O(t^{1-\alpha})\). At equality a rotating self-adjoint matrix couples two conjugate frequencies. For suitable data, the transformed equation is incompatible with decay by the Abelian limit at zero. A related choice of parameters gives an incompatibility in the open right half-plane in Counterexample~\ref{ex:rotate}.

When \(L=-A(0)\) has no gap at zero, freezing the operator is useful only if the error still tends to zero for a possibly unbounded trajectory. In Lemma~\ref{lem:factor} we factor the perturbation, as a form, through \(W=L(L+\eta I)^{-1/2}\) on both sides. This weight is of order \(L\) on the low spectrum, and the same localized estimate gives
\[
       \|u(t)-h_L(t)\|=O\!\left(t^{1-\alpha}\log(2+t)\right),
\]
where \(h_L\) is the solution for \(-L\) with the same data. Its position term converges to \(P_{\ker L}x_0\). For the velocity term \(tE_{\alpha,2}(-t^\alpha L)x_1\), the squared norm on \([0,c t^{-\alpha}]\) is bounded below by a constant times \(t^2 F(c t^{-\alpha})\), where \(F(r)=\|\mathbf1_{[0,r]}(L)x_1\|^2\). Summing over the remaining dyadic spectral intervals gives the reverse estimates. This is where \(F(r)=O(r^{2/\alpha})\) yields boundedness and \(F(r)=o(r^{2/\alpha})\) yields strong convergence. In the bounded case the velocity term tends weakly to zero, so any strong periodic profile must be the constant \(P_{\ker L}x_0\) (Lemma~\ref{lem:mass}).

For periodic forcing, first construct the profile on \(K^\perp\). Below order one, comparing \(u(t+nT)\) with \(u(t)\) leaves only the history before \(nT\). Strict dissipativity bounds their difference by a multiple of \(E_\alpha(-\mu t^\alpha)\) uniformly in \(n\). The successive restrictions to a period are therefore uniformly Cauchy. Above order one, averaging the energy forms gives a fixed positive operator and a relative perturbation bounded by \(\tanh(\ell T/4)<s_\alpha\) (Lemma~\ref{lem:formred}). The multiplier estimate gives a periodic solution on the time circle. The contribution of its history at negative times tends to zero on the half-line, and localization proves attraction (Lemma~\ref{lem:per}).

It remains to project the forcing onto \(K\). Write \(P=P_K\). Below order one, \(Pu=Px_0+I^\alpha(Pf)\), so only the mean of \(Pf\) can produce growth. Above order one, after this mean cancels, \(G(t)=\int_0^t Pf(s)\dd s\) is periodic with mean \(-T^{-1}\int_0^T sPf(s)\dd s\). The identity \(I^\alpha(Pf)=I^{\alpha-1}G\) then gives a possible \(t^{\alpha-1}\) term in addition to \(tPx_1\). The two powers are distinct, so both coefficients must vanish. Since \(\Ran A(0)=K^\perp\) under the gap hypothesis, these cancellations give precisely the three range conditions in Theorem~\ref{th:class}.

\section{The half-line problem and exact periodicity}\label{sec:main}
\subsection{Solution classes and initial coefficients for \order{\(\alpha>0\)}{positive order}}
Let \(X\) be a real or complex Banach space. All vector integrals are Bochner integrals. We complexify real spaces for Fourier or Laplace transforms. The operators \(A(t):D(A(t))\subset X\to X\) are linear, closed and densely defined. Periodicity of \(A\) includes equality of domains. In a Hilbert space \(H\) we take the inner product linear in its first argument.

Write \(m=\lceil\alpha\rceil\). The causal kernel \(g_\gamma(t)=t^{\gamma-1}/\Gamma(\gamma)\) for \(t>0\) is extended by zero to \(t<0\). We write \(I^\gamma h=g_\gamma*h\) and \(I^0h=h\). For \(u\in W^{m,1}(0,S;X)\) on every finite interval, the classical Caputo derivative of noninteger order is \(I^{m-\alpha}u^{(m)}\). At integer orders we use the ordinary derivative.

A \emph{global integral solution with coefficients \(x_0,\ldots,x_{m-1}\in X\)} is a continuous \(u:[0,\infty)\to X\) such that \(u(t)\in D(A(t))\) almost everywhere, \(Au,f\in L^1_{\loc}([0,\infty);X)\), and
\begin{equation}\label{eq:int}
 u(t)=P_x(t)+I^\alpha(Au+f)(t)\quad\text{a.e.},\qquad
 P_x(t)=\sum_{j=0}^{m-1}\frac{t^j}{j!}x_j .
\end{equation}
Here \(Au\) denotes the function \(s\mapsto A(s)u(s)\). For a classical Caputo solution, fractional integration of the equation gives \eqref{eq:int} with \(x_j=u^{(j)}(0)\). Conversely, if \(F=Au+f\) is bounded near zero, the \(j\)-th derivative of \(I^\alpha F\), for \(0\le j<m\), is \(I^{\alpha-j}F=O(t^{\alpha-j})\) there. In this case the right traces agree with the coefficients. With only \(F\in L^1_{\loc}\), taking \(A=0\) and \(f=g_{m-\alpha}e\) at a noninteger order gives \(I^\alpha f=g_m e\). Thus the highest trace of the continuous trajectory is \(x_{m-1}+e\). Throughout, \(x_1\) denotes the coefficient of \(t\) in \eqref{eq:int} when this term occurs.

Results about integral solutions below apply to every global trajectory satisfying \eqref{eq:int}. Theorem~\ref{th:sharp} constructs a global mild solution for every pair of Hilbert-space data. Theorem~\ref{th:form} establishes global variational existence for energy data.

\Needspace{12\baselineskip}
We use the following conventions for convergence to a profile and for period increments.

\begin{definition}[Four periodicity properties]\label{def:period}
Fix \(T>0\) and \(u\in C([0,\infty);X)\).
\begin{enumerate}
\item \(u\) is \emph{\(T\)-periodic} if \(u(t+T)=u(t)\) for all \(t\ge0\).
\item It is \emph{eventually \(T\)-periodic} if the same equality holds for all \(t\ge t_*\) for some \(t_*\ge0\).
\item It is \emph{asymptotically \(T\)-periodic} if some \(p\in C(\R;X)\) is \(T\)-periodic and \(\norm{u(t)-p(t)}\to0\). We call \(p\) its profile.
\item It is \emph{\(S\)-asymptotically \(T\)-periodic} if it is bounded and \(\norm{u(t+T)-u(t)}\to0\).
\end{enumerate}
\end{definition}

A period need not be minimal. In (iii), \(u(nT+\cdot)\) converges uniformly on \([0,T]\) to the unique profile. In (iv), the distance between two successive restrictions tends to zero.

\Needspace{11\baselineskip}
\subsection{Rigidity at noninteger orders for \order{\(f=0\) and \(f\not\equiv0\)}{zero and nonzero forcing}}
A finite initial transient still contributes to every later Caputo derivative. Here both the coefficients and the solution may start repeating only after such a transient.

\begin{theorem}[Rigidity with a periodic tail]\label{th:rigid}
Let \(\alpha>0\) be noninteger. Suppose \(A\) and \(f\) are \(T\)-periodic from some time \(a\ge0\) onward, with periodicity almost everywhere for \(f\). For an integral solution of \eqref{eq:caputo}, eventual \(T\)-periodicity, \(T\)-periodicity and the identity \(u(t)=x_0\) on \([0,\infty)\) are equivalent. The constant solutions are precisely the common equilibria with data
\begin{equation}\label{eq:eqm}
 x_0\in D(A(t)),\quad A(t)x_0+f(t)=0\quad\text{a.e. on }(0,\infty),
 \qquad x_j=0\quad(1\le j<m).
\end{equation}
\end{theorem}

\Needspace{9\baselineskip}
For zero forcing the equilibrium condition reduces to membership in the instantaneous kernels.

\begin{corollary}[Homogeneous rigidity]\label{cor:rigid}
For \(f=0\) and an eventually \(T\)-periodic \(A\), at every noninteger order the only eventually \(T\)-periodic solutions are constant on the whole half-line. They are exactly \(u=x_0\) with \(x_0\in\ker A(t)\) almost everywhere and all higher initial data zero. Each such vector gives a \(T\)-periodic solution.
\end{corollary}

At integer order \(m\ge1\), a nonconstant smooth periodic \(u\) already gives an exactly periodic forced solution with \(A=0\) and \(f=u^{(m)}\).

\section{The homogeneous equation \order{\((f=0)\)}{(f = 0)}}\label{sec:hom}
Throughout this section \(H\) denotes a real or complex Hilbert space.
\subsection{Subdiffusion \order{\((0<\alpha<1)\)}{(order below one)}}
Write \(E_{\alpha,\beta}(z)=\sum_{j=0}^\infty z^j/\Gamma(\alpha j+\beta)\) and \(E_\alpha=E_{\alpha,1}\).

\Needspace{9\baselineskip}
Vergara and Zacher \cite[Corollary~1.1]{vz} obtained a scalar relaxation bound for Dirichlet subdiffusion with time-dependent elliptic coefficients. In the presence of a fixed kernel, the same bound applies to the orthogonal component of an integral solution.

\begin{theorem}[Relaxation to a fixed kernel]\label{th:gaplow}
Let \(0<\alpha\le1\), \(f=0\), and let \(A(t)\) be self-adjoint. Suppose that \(\ker A(t)=K\) and \(\sigma(A(t))\subset(-\infty,-\mu]\cup\{0\}\) for a fixed closed subspace \(K\), a number \(\mu>0\), and all \(t\ge0\). With \(P=P_K\) the orthogonal projection, every solution satisfies
\begin{equation}\label{eq:gaplow}
 \norm{u(t)-Px_0}\le E_\alpha(-\mu t^\alpha)\norm{(I-P)x_0},\qquad t\ge0 .
\end{equation}
Thus \(u(t)\to Px_0\), including for nonperiodic coefficients and varying domains.
\end{theorem}

\Needspace{9\baselineskip}
Ren, Wang and Fe\v{c}kan \cite{renwang} obtained vanishing period increments for semilinear Caputo equations under a contraction hypothesis. For a dissipative periodic family the history on the first period gives the following explicit bound.

\begin{theorem}[Period increments in a dissipative family]\label{th:incr}
Let \(0<\alpha<1\), \(f=0\), and suppose \(A(t)\) is \(T\)-periodic and dissipative, that is, \(\Real\ip{A(t)x}{x}\le0\) for \(x\in D(A(t))\). Every solution is \(S\)-asymptotically \(T\)-periodic, with
\begin{equation}\label{eq:incr}
 \norm{u(t)}\le\norm{x_0},\qquad
 \norm{u(t+T)-u(t)}\le
 \frac{2\sin(\pi\alpha)}{\pi(1-\alpha)}
 \left(\frac{T}{t}\right)^{1-\alpha}\norm{x_0},\qquad t>0 .
\end{equation}
\end{theorem}

\Needspace{9\baselineskip}
Gallegos and Duarte-Mermoud \cite[Theorem~4 and Example~6]{gallegos} proved decay for nonpositive periodic matrices that are strictly negative at some time. They also studied excitation for rank-one coefficients \(-w(t)w(t)^*\) \cite{gradient}. The bounded operator \(I-(I-A(t))^{-1}\) gives a period average even when \(A(t)\) is unbounded and has a nontrivial kernel at every time.

\begin{theorem}[The averaged resolvent]\label{th:avg}
Let \(0<\alpha<1\), \(f=0\), and suppose \(A(t)=A(t)^*\le0\) is \(T\)-periodic with \(t\mapsto(I-A(t))^{-1}\) strongly continuous. Define, with the integral taken strongly,
\begin{equation}\label{eq:avg}
 Q(t)=I-(I-A(t))^{-1},\qquad \bar Q=T^{-1}\int_0^T Q(s)\dd s,\qquad
 K=\bigcap_{0\le s\le T}\ker A(s).
\end{equation}
If an integral solution has a \(T\)-periodic profile, it is the constant \(P_Kx_0\). If, in addition, \(\ip{\bar Q x}{x}\ge\delta\norm{x}^2\) on \(K^\perp\) for some \(\delta>0\), then every integral solution converges strongly to \(P_Kx_0\).
\end{theorem}

\Needspace{9\baselineskip}
If the resolvents are compact and norm-continuous in time, their average is compact. This gives the coercivity required in Theorem~\ref{th:avg}.

\begin{corollary}[Compact resolvents]\label{cor:compact}
Under the hypotheses of Theorem~\ref{th:avg}, if the resolvents \((I-A(t))^{-1}\) are compact and depend norm-continuously on \(t\), every solution converges to \(P_Kx_0\).
\end{corollary}

For instance, on \(\R^2\) take \(A(t)=-v(t)v(t)^\top\), where \(v(t)=(\cos t,\sin t)^\top\). Each \(A(t)\) has a one-dimensional kernel. Nevertheless \(Q(t)=v(t)v(t)^\top/2\), so \(\bar Q=I/4\) over a period of length \(\pi\), and every trajectory tends to zero. Coercivity of \(\bar Q\) is sufficient for strong convergence and can fail even when all trajectories decay. Indeed, for \(Ae_n=-e_n/n\) on \(\ell^2\) one has \(\bar Qe_n=e_n/(n+1)\), and \(u_n(t)=E_\alpha(-t^\alpha/n)x_{0,n}\). Dominated convergence gives \(\|u(t)\|_{\ell^2}\to0\).

\subsection{Sharp stability for \order{\(1<\alpha<2\)}{orders between one and two}}
We first consider bounded additive perturbations on the half-line. Periodicity will enter in the examples establishing sharpness and instability.
Set \(\sa=\sin(\pi\alpha/2)\). For a fixed self-adjoint \(B\ge0\) define, by spectral calculus,
\begin{equation}\label{eq:kernels}
 \begin{aligned}
 G_B(t)&=t^{\alpha-1}E_{\alpha,\alpha}(-t^\alpha B),\\
 h_B(t)&=E_{\alpha,1}(-t^\alpha B)x_0+tE_{\alpha,2}(-t^\alpha B)x_1 .
 \end{aligned}
\end{equation}
For \(A(t)=-B+C(t)\) with bounded perturbation, a \emph{mild solution} with data \(x_0,x_1\in H\) is a continuous \(H\)-valued function satisfying
\begin{equation}\label{eq:mild}
 u(t)=h_B(t)+\int_0^t G_B(t-s)C(s)u(s)\dd s,\qquad t\ge0 .
\end{equation}

\Needspace{9\baselineskip}
For constant matrix uncertainty, the bound of Ma, Lu, Chen and Chen \cite[Theorem~3.2]{ma} specializes to \(\mu\sa\) about \(-\mu I\). Take the structure matrices, the similarity and the Lyapunov matrix equal to the identity in their formula~(3.9). We allow a time-dependent perturbation of a possibly unbounded self-adjoint operator and obtain pointwise decay below the same radius.

\begin{theorem}[A sharp bounded perturbation criterion]\label{th:sharp}
Suppose \(1<\alpha<2\), \(f=0\), and \(B=B^*\ge\mu I>0\). Let \(A(t)=-B+C(t)\) on \(D(B)\), with \(C:[0,\infty)\to\LL(H)\) norm-continuous. For every \(x_0,x_1\in H\), there exists a unique global mild solution. Every integral solution with these coefficients agrees with it. If
\begin{equation}\label{eq:sharp}
d=\sup_{t\ge0}\norm{C(t)}<\mu\sa ,
\end{equation}
then \(\|u(t)\|=O(t^{1-\alpha})\) as \(t\to\infty\). The exponent is optimal for general initial data. The uniform radius \(\mu\sa\) is optimal even within the class of periodic self-adjoint perturbations. At equality a mild solution can fail to decay. In particular, for \(A(t)=\Delta-V(t)\) on a torus with a norm-continuous potential satisfying \(mI\le V(t)\le MI\), \(0<m\le M\), the same rate holds if \((M-m)/(M+m)<\sa\).
\end{theorem}

\Needspace{9\baselineskip}
A rotating two-dimensional mode also yields unbounded motion while the entire instantaneous spectrum stays fixed. The construction works for every \(\alpha>1\).

\begin{counterex}[A fixed negative spectrum and unbounded motion]\label{ex:rotate}
For each \(\alpha>1\) there is a periodic family of unbounded self-adjoint operators, analytic in \(\LL(D,H)\) on a common domain \(D\) with its graph norm, and an unbounded global solution for \(f=0\). The spectrum is independent of time and is contained in \((-\infty,-\mu]\) for some \(\mu>0\).
\end{counterex}

\Needspace{11\baselineskip}
\subsection{Form variation and low frequencies for \order{\(1<\alpha<2\)}{orders between one and two}}
We use a bound on the variation of the energy form over a period to control the long-time drift. It applies to families such as \(A(t)=a(t)\Delta\), where differences of the operators can be unbounded.

\begin{theorem}[Variation of the quadratic form]\label{th:form}
Let \(1<\alpha<2\), \(H\) be separable, and \(A(t)\) be a \(T\)-periodic self-adjoint family on a common operator domain \(D\). Suppose
\begin{equation}\label{eq:spec}
                 \sigma(A(t))\subset(-\infty,-\mu]\cup\{0\}
                 \quad(t\ge0),\qquad \mu>0 .
\end{equation}
For each \(x\in D\) let \(A(\cdot)x\) be \(C^1\). Assume that some \(\ell\ge0\) satisfies
\begin{equation}\label{eq:variation}
 |\ip{A'(t)x}{x}|\le\ell|\ip{A(t)x}{x}|\quad(t\ge0,\ x\in D),
 \qquad \ell T<4\operatorname{arctanh}\sa .
\end{equation}
All kernels coincide with \(K=\ker A(0)\). For \(f=0\) every integral solution satisfies
\begin{equation}\label{eq:drift}
          u(t)=P_Kx_0+tP_Kx_1+o_H(1)\qquad(t\to\infty).
\end{equation}
For \(V=D((-A(0))^{1/2})\), \(x_0\in V\), \(x_1\in H\), there is also a unique global variational solution in \(C([0,\infty);H)\cap L^2_{\loc}([0,\infty);V)\), with the same asymptotic formula. Here \eqref{eq:int} holds in the dual of the form domain, with \(H\) as pivot and \(A(t)\) acting by its form. In both classes boundedness is equivalent to \(P_Kx_1=0\). Then \(u(t)\to P_Kx_0\). If zero belongs to the resolvent set, every solution tends to zero.
\end{theorem}

\Needspace{9\baselineskip}
Yamamoto \cite{yamamoto} related the decay of solutions for a fixed elliptic operator to their initial data. When the spectrum accumulates at zero, low-frequency velocity can prevent even boundedness. The next result gives two thresholds on the same spectral distribution for a nonautonomous family.

\begin{theorem}[Low spectral mass without a gap]\label{th:lowmass}
Let \(1<\alpha<2\), \(H\) be separable, and \(A(t)=A(t)^*\le0\) be a \(T\)-periodic family on a common domain \(D\), with \(A(\cdot)x\) continuous for every \(x\in D\). Write \(L=-A(0)\). Suppose that for some \(0\le d<\sa\), \(0\le M<\infty\), all \(0\le t\le T\) and all \(x\in D\),
\begin{equation}\label{eq:lowhyp}
 \norm{(A(t)-A(0))x}\le d\norm{Lx},\qquad
 |\ip{(A(t)-A(0))x}{x}|\le M\norm{Lx}^2 .
\end{equation}
Set \(K=\ker L\), \(P=P_K\), and \(F(r)=\norm{\ind_{[0,r]}(L)x_1}^2\). Every homogeneous integral solution with coefficients \(x_0,x_1\in H\) has the following properties.
\begin{enumerate}
\item exact and eventual \(T\)-periodicity are each equivalent to \(x_0\in K\) and \(x_1=0\);
\item a \(T\)-periodic profile exists exactly when \(F(r)=o(r^{2/\alpha})\) as \(r\downarrow0\). The profile is \(Px_0\);
\item \(S\)-asymptotic \(T\)-periodicity is equivalent both to boundedness and to \(F(r)=O(r^{2/\alpha})\) as \(r\downarrow0\). In this case \(\norm{u(t+h)-u(t)}\to0\) for every fixed \(h>0\).
\end{enumerate}
\end{theorem}

The borderline can be attained by a family of noncommuting operators. On \(L^2(0,1)\), take \((Lz)(\lambda)=\lambda z(\lambda)\), let \(P_c\) project onto the constant functions and set
\[
 A(t)=-L+\varepsilon\sin(t)\,LP_cL,\qquad 0<\varepsilon<\sa .
\]
Here \(0\le LP_cL\le L^2\le L\) and \(\|LP_cLz\|\le\|Lz\|\), so \eqref{eq:lowhyp} holds with \(d=M=\varepsilon\). The range of \(LP_cL\) is spanned by \(\lambda\mapsto\lambda\), which is not invariant under \(L\). In particular \(A(0)\) and \(A(\pi/2)\) do not commute. As the family is bounded and norm-continuous, Volterra iteration gives a global integral solution for all data. With \(x_0=0\) and \(x_1(\lambda)=(2/\alpha)^{1/2}\lambda^{1/\alpha-1/2}\), one has \(F(r)=r^{2/\alpha}\) for \(0<r<1\). The trajectory is bounded, its increments vanish for every fixed time shift, and it has no periodic profile. The same data give the autonomous example when \(\varepsilon=0\).

\section{The forced equation \order{\((f\not\equiv0)\)}{(nonzero periodic forcing)}}\label{sec:force}
Let \(H\) be a Hilbert space and \(f:\R\to H\) a continuous \(T\)-periodic force. The results also include \(f=0\) as a special case. The force may have a nonzero component along a common kernel of \(A(t)\). To describe that component, write
\begin{equation}\label{eq:moments}
 \mathcal R=\Ran A(0),\qquad
 F_0=\int_0^T f(s)\dd s,\qquad F_1=\int_0^T s f(s)\dd s .
\end{equation}
The moments are taken from the lower terminal of the Caputo derivative. Exact and eventual periodicity at noninteger orders are governed by Theorem~\ref{th:rigid} throughout.

\subsection{Subdiffusion \order{\((0<\alpha<1)\)}{(order below one)}}

\Needspace{9\baselineskip}
Chen and Chen \cite{chenchen} proved attraction to a common periodic profile for fractional neural networks with periodic input. For the Hilbert-space equation, comparison of histories gives a bound uniform in the number of elapsed periods.

\begin{theorem}[Periodic forcing under dissipativity]\label{th:forcedlow}
Let \(0<\alpha<1\). Suppose the family \(A\) and the continuous force \(f:\R\to H\) have period \(T\), and assume \(\Real\ip{A(t)x}{x}\le-\mu\norm{x}^2\) for all \(x\in D(A(t))\), with \(\mu\ge0\).
\begin{enumerate}
\item If \(\mu=0\), every global integral solution satisfies \(\norm{u(t+T)-u(t)}=O(t^{\alpha-1})\). Property (iv) of Definition~\ref{def:period} is equivalent to boundedness.
\item If \(\mu>0\) and at least one global integral solution exists, there is a unique continuous \(T\)-periodic profile \(p\) attracting every global integral solution. For each such solution, with \(b=\max\{\norm{x_0},\norm{f}_\infty/\mu\}\),
\begin{equation}\label{eq:forcedlow}
       \norm{u(t)-p(t)}\le 2b E_\alpha(-\mu t^\alpha),\qquad t\ge0 .
\end{equation}
Each such solution is both asymptotically and \(S\)-asymptotically \(T\)-periodic.
\end{enumerate}
For every admissible \(\mu\), exact and eventual \(T\)-periodicity are each equivalent to the equilibrium conditions \eqref{eq:eqm}.
\end{theorem}
Strict dissipativity alone does not ensure existence for arbitrary data. For example, on \(L^2(0,1)\) let \(Av=v'-\mu v\) with \(D(A)=H^1_0(0,1)\), \(\mu>0\), \(f=0\) and \(x_0=1\). Integration by parts gives \(\Real\ip{Av}{v}=-\mu\|v\|^2\). Given \(\kappa>0\), the function \(w(s)=e^{-(\kappa+\mu)s}\) satisfies \(A^*w=\kappa w\). Testing any putative global integral solution against \(w\) gives \(\ip{u(t)}{w}=\ip{x_0}{w}E_\alpha(\kappa t^\alpha)\), which grows without bound. This contradicts the norm estimate of Theorem~\ref{th:incr}.
\Needspace{9\baselineskip}
Area, Losada and Nieto \cite{area} characterized boundedness of scalar fractional integrals by the mean of the periodic integrand. The decomposition of Fe\v{c}kan \cite[Theorem~1]{feckan} gives a periodic profile for the mean-zero component in Banach spaces. A fixed kernel allows us to combine this criterion with Theorem~\ref{th:forcedlow}.

\begin{theorem}[The mean-force criterion]\label{th:classlow}
Let \(0<\alpha<1\), let \(H\) be separable, and suppose \(A(t)\) is self-adjoint and \(T\)-periodic with fixed kernel \(K\) and spectrum satisfying \eqref{eq:spec}. The operator domains may vary. For every integral solution, boundedness, \(S\)-asymptotic \(T\)-periodicity and convergence to a continuous \(T\)-periodic profile are equivalent. They hold precisely when
\begin{equation}\label{eq:meancriterion}
                        F_0\in\mathcal R.
\end{equation}
Exact and eventual \(T\)-periodicity are each equivalent to the equilibrium conditions \eqref{eq:eqm}. If \(K=\{0\}\), all integral solutions approach the same profile.
\end{theorem}
The fixed-kernel hypothesis matters even in \(\R^2\). For \(v(t)=(\cos t,\sin t)^\top\), set \(A(t)=-v(t)v(t)^\top\) and \(f(t)=-A(t)e_2\). The constant solution \(u=e_2\) is bounded, and \(\sigma(A(t))=\{-1,0\}\) for every \(t\). Yet \(F_0=(\pi/2)e_2\notin\Ran A(0)\) for the common period \(T=\pi\).
\Needspace{11\baselineskip}
\subsection{Diffusion-wave orders \order{\((1<\alpha<2)\)}{(orders between one and two)}}
Ren, Wang and O'Regan \cite{renoregan} studied the existence and uniqueness of asymptotically periodic solutions for fractional evolution equations of order between one and two. Here the force may act along a neutral subspace. Boundedness then requires cancellation of two force moments and of the initial velocity along that subspace.

\begin{theorem}[The two-moment criterion]\label{th:class}
Let \(1<\alpha<2\), let \(H\) be separable, and let \(A(t)\) be a \(T\)-periodic self-adjoint family on a common domain \(D\). Suppose \(A(\cdot)x\) is \(C^1\) for each \(x\in D\), and assume the spectral gap \eqref{eq:spec} and the variation bound \eqref{eq:variation}. For every integral solution, boundedness, \(S\)-asymptotic \(T\)-periodicity and convergence to a continuous \(T\)-periodic profile are equivalent. They hold precisely when
\begin{equation}\label{eq:criteria}
 F_0\in\mathcal R,\qquad F_1\in\mathcal R,\qquad x_1\in\mathcal R.
\end{equation}
Exact and eventual \(T\)-periodicity are each equivalent to \eqref{eq:eqm}. If the common kernel is trivial, all integral solutions approach the same profile.
\end{theorem}

\Needspace{9\baselineskip}
The two scalar forces below are those of Area, Losada and Nieto \cite[Remark~6 in the preprint]{area}. On the constant Neumann mode they isolate the contribution of the first moment.

\begin{example}[Two mean-zero Neumann forces]\label{ex:neumann}
Let \(1<\alpha<2\), \(H=L^2(0,\pi)\), and \(A(t)=(2+\sin t)\Delta_N\), where \(\Delta_N\) is the Neumann Laplacian. This unbounded self-adjoint family has common domain and period \(2\pi\). Let \(e\) be the normalized constant function and set \(x_0=x_1=0\). For forcing in the direction of \(e\) the spatially constant solution is \(I^\alpha f\). For the two forces below it satisfies
\begin{equation}\label{eq:neumann}
\begin{aligned}
 f(t)=\cos(t)e:\quad &u(t)=\cos(t-\pi\alpha/2)e+o_H(1),\\
 f(t)=\sin(t)e:\quad &u(t)=t^{\alpha-1}e/\Gamma(\alpha)+O_H(1).
\end{aligned}
\end{equation}
The cosine force gives a periodic profile without exact repetition. The sine force gives an unbounded solution. These calculations hold throughout \(1<\alpha<2\) because the trajectories lie in \(\ker\Delta_N\).
For the full operator family, the variation hypothesis of Theorem~\ref{th:class} holds precisely for
\[
  1<\alpha<2-\frac{2}{\pi}\arcsin\!\left(\tanh\frac{\pi}{2\sqrt{3}}\right)
  \simeq 1.48861 .
\]
\end{example}

\Needspace{11\baselineskip}
\subsection{Resonance and instability for \order{\(\alpha\ge2\)}{orders at least two}}
On the first Dirichlet mode, order two gives harmonic resonance. At higher orders the scalar transform has a pole in the open right half-plane. Both mechanisms yield growth even when the two force moments vanish.

\begin{counterex}[The obstruction at order two and above]\label{ex:res}
Let \(A(t)=\Delta_D\) on \(L^2(0,\pi)\), with homogeneous Dirichlet conditions. Take its normalized first eigenfunction \(e\), so \(\Delta_De=-e\), put \(f(t)=\cos(t)e\), and set all initial data to zero. This constant self-adjoint operator is strictly negative, and \(F_0=F_1=0\) for \(T=2\pi\). For every \(\alpha\ge2\) the solution is unbounded.
\end{counterex}

% Auxiliary estimates and proofs.

\section{Auxiliary lemmas}\label{sec:lemmas}
\Needspace{11\baselineskip}
\subsection{Memory and exact repetition}
Bourdin and Ferreira's scalar polynomial-tail lemma \cite[Lemma~A.2]{bourdin} applies to the causal difference \(b=F_+-F_+(\cdot-T)\), where the subscript denotes extension by zero. Indeed, \(b\) has compact support and, past that support and both transients, \(I^\alpha b=P_x(\cdot-T)-P_x\) is polynomial. The cited lemma with exponent \(\alpha-1\), applied to scalar functionals, gives \(b=0\). Causality then gives \(F=0\). The Laplace proof below gives the result directly for Banach-valued functions.

\begin{lemma}[A branch point and a periodic tail]\label{lem:branch}
Let \(\alpha>0\) be noninteger, \(F\in L^1_{\loc}([0,\infty);X)\), and \(u=P_x+I^\alpha F\) be continuous. If \(u\) and \(F\) are eventually \(T\)-periodic (almost everywhere for \(F\)), then \(F=0\) almost everywhere and \(P_x=u=x_0\).
\end{lemma}
\begin{proof}
For either \(h=u\) or \(h=F\) choose \(a\) beyond both transients. Periodicity gives absolute convergence of its Laplace integral for \(\Real z>0\). Summing by periods gives
\begin{equation}\label{eq:mero}
 \widehat h(z)=\int_0^a e^{-zt}h(t)\dd t+
 \frac{\int_a^{a+T}e^{-zt}h(t)\dd t}{1-e^{-Tz}} .
\end{equation}
Both finite-interval integrals are entire in the complexified space, by differentiation on finite intervals. Thus \(\widehat h\) is meromorphic near zero. Absolute convergence and Fubini's theorem, applied first on the positive real axis, give
\begin{equation}\label{eq:branch}
 \widehat F(z)=z^\alpha
 \left(\widehat u(z)-\sum_{j=0}^{m-1}x_j z^{-j-1}\right).
\end{equation}
Apply a continuous linear functional. A nonzero meromorphic germ in parentheses has an integer leading exponent \(k\), whereas the resulting left side would have leading exponent \(k+\alpha\). This is impossible for a meromorphic function. Thus all scalar germs vanish. Analytic continuation gives \(\widehat F(z)=0\) throughout the right half-plane. Laplace uniqueness yields \(F=0\) almost everywhere (a Bochner measurable function is essentially separably valued, so a countable norming set on that subspace suffices). Continuity gives \(u=P_x\) everywhere. An eventually periodic polynomial is bounded and hence constant.
\end{proof}

\Needspace{9\baselineskip}
The mean-zero case of Fe\v{c}kan's Theorem~1 and Remark~1 \cite{feckan} already gives a periodic term with an \(O(t^{\beta-1})\) remainder for a Banach-valued integral. We record that term as a Weyl integral and compute its multiplier on a single harmonic for Example~\ref{ex:neumann}.

\begin{lemma}[The periodic tail of a fractional integral]\label{lem:primitive}
If \(b:\R\to H\) is continuous, \(T\)-periodic and of mean zero, and \(0<\beta<1\), then
\begin{equation}\label{eq:Weyl}
 q_\beta(t)=\frac{1}{\Gamma(\beta)}\int_0^\infty r^{\beta-1}b(t-r)\dd r
 \quad\hbox{exists},\qquad
 I^\beta b(t)=q_\beta(t)+O(t^{\beta-1})\quad(t\to\infty).
\end{equation}
The function \(q_\beta\) is continuous and \(T\)-periodic. In a complexification the multiplier on \(e^{\ii\omega t}\), \(\omega\ne0\), is \((\ii\omega)^{-\beta}\) with the principal power.
\end{lemma}
\begin{proof}
A periodic primitive of \(b\) is bounded. Integrating by parts on \([R,S]\), \(S>R>0\), bounds the norm of the tail by a constant times \(R^{\beta-1}\), independently of \(t,S\). On compact integration intervals continuity follows by dominated convergence. This proves uniform convergence to a continuous periodic function, and the tail estimate with \(R=t\) gives \eqref{eq:Weyl}. For the harmonic multiply the integrand by \(e^{-\varepsilon r}\). The gamma integral gives \((\varepsilon+\ii\omega)^{-\beta}\). The same integration by parts controls the damped tail uniformly in \(\varepsilon>0\), since \(r^{\beta-1}e^{-\varepsilon r}\) is decreasing. Now let \(\varepsilon\downarrow0\).
\end{proof}

\subsection{Causal comparison and quadratic dissipation}
For this subsection \(0<\alpha<1\). Put \(k=g_{1-\alpha}\) and \(\Dc v=\partial_t(k*v)\) for causal distributions (supported in \([0,\infty)\)). Write \(v_+\) for extension from positive time by zero. Then \eqref{eq:int} gives \(\Dc u_+=(Au+f)_++kx_0\). For \(\mu>0\) set
\begin{equation}\label{eq:scalar}
 e_\mu(t)=E_\alpha(-\mu t^\alpha),\qquad
 r_\mu(t)=-e_\mu'(t)/\mu=t^{\alpha-1}E_{\alpha,\alpha}(-\mu t^\alpha),
 \qquad r_0=g_\alpha
\end{equation}
on \(t>0\), with zero extensions. The scalar Laplace transforms of \(r_\mu,e_\mu\) are \((z^\alpha+\mu)^{-1}\) and \(z^{\alpha-1}(z^\alpha+\mu)^{-1}\). In particular \(r_\mu*k=e_\mu\) and \(\int_0^t r_\mu=(1-e_\mu(t))/\mu\). Strict positivity, \(e_\mu(0+)=1\), and \(e_\mu(\infty)=0\) follow from the classical representation \cite{gkmr}
\begin{equation}\label{eq:density}
 e_\mu(t)=\frac{\mu\sin(\pi\alpha)}{\pi}
 \int_0^\infty
 \frac{e^{-st}s^{\alpha-1}}{s^{2\alpha}+2\mu s^\alpha\cos(\pi\alpha)+\mu^2}\dd s .
\end{equation}
Thus if \((\Dc+\mu)v\le h\) in causal scalar distributions, \(v\le r_\mu*h\). Indeed the nonnegative difference on the right of the differential inequality is a measure, convolution with \(r_\mu\) preserves its sign, and the transform identity shows that \(r_\mu\) is the causal inverse. The argument is local in time by truncation.

\Needspace{9\baselineskip}
Vergara and Zacher \cite[Lemmas~2.3 and~3.3]{vz} derived the convolution energy identity and a Hilbert-space norm inequality. We use them in distributional form for locally integrable right-hand sides. Retaining the quadratic remainder over the preceding period gives the variance estimate needed for Theorem~\ref{th:avg}.

\begin{lemma}[Convexity for locally integrable right-hand sides]\label{lem:energy}
Suppose \(y\) is causal, locally bounded, and \(\Dc y=F\in L^1_{\loc}\) causally. If \(F=A(t)y+h\) for positive time, \(y(t)\in D(A(t))\) almost everywhere, \(A(\cdot)y,h\in L^1_{\loc}\), and \(\Real\ip{A(t)y}{y}\le-\mu\norm{y}^2\), then
\begin{equation}\label{eq:normcomparison}
                 \norm{y(t)}\le(r_\mu*\norm{h})(t) \quad\text{a.e.}
\end{equation}
For a continuous \(v\) on the half-line satisfying \(v=v_0+I^\alpha F_0\) with \(F_0\in L^1_{\loc}([0,\infty);H)\), put \(E=\norm v^2\) and \(E_0=\norm{v_0}^2\). For any \(T>0\), in distributions on the positive half-line, with the causal initial convention,
\begin{equation}\label{eq:quadratic}
 \Dc(E_+-E_0\ind_{(0,\infty)})+
 \frac{\alpha}{\Gamma(1-\alpha)T^{1+\alpha}}
 \int_{\max(0,t-T)}^t\norm{v(t)-v(s)}^2\dd s
 \le 2\Real\ip{F_0(t)}{v(t)} .
\end{equation}
\end{lemma}
\begin{proof}
For the first assertion extend \(y\) by zero. For the second extend \(v\) by \(v_0\) on the negative half-line. Denote the resulting path by \(z\) and its past constant by \(c\). On the line the derivative of \(k*(z-c)\) equals the given right-hand side, extended by zero, by \(k*g_\alpha=\ind_{(0,\infty)}\). Smooth both sides by convolution with a nonnegative smooth unit mass supported in \((0,\varepsilon)\). For the smoothed path \(z_\varepsilon\), integration by parts gives its derivative of order \(\alpha\) as
\begin{equation}\label{eq:marchaud}
 \mathcal D^\alpha z_\varepsilon(t)=
 \frac{\alpha}{\Gamma(1-\alpha)}
 \int_0^\infty \frac{z_\varepsilon(t)-z_\varepsilon(t-r)}{r^{1+\alpha}}\dd r .
\end{equation}
The integrand before division is \(O(r)\) near zero. For large \(r\) the path has constant past. For a differentiable convex real function \(\Phi\) on the underlying real Hilbert space, the tangent inequality bounds \(\mathcal D^\alpha\Phi(z_\varepsilon)\) above by \(\Phi'(z_\varepsilon)\mathcal D^\alpha z_\varepsilon\). For \(\Phi(z)=\norm z^2\) the difference between the upper bound and the derivative is exactly the integral in \eqref{eq:marchaud} with numerator \(\norm{z_\varepsilon(t)-z_\varepsilon(t-r)}^2\).

On compact time intervals the smoothed paths are uniformly bounded and converge almost everywhere. The smoothed right sides converge in \(L^1\). Thus the products converge in \(L^1\) for the quadratic function and for \(\Phi_\delta(z)=(\norm z^2+\delta^2)^{1/2}-\delta\). The derivatives on the left converge in distributions by local \(L^1\) convergence before differentiation. For the quadratic remainder restrict to \(0<r<\min(t,T)\), use \(r^{-1-\alpha}\ge T^{-1-\alpha}\), and apply Fatou's lemma against nonnegative test functions. This gives \eqref{eq:quadratic}, also across the origin with zero extension of the inequality. For the norm, let \(\delta\downarrow0\). The gradients have norm at most one and the dissipation term is at most \(-\mu\norm y^2/(\norm y^2+\delta^2)^{1/2}\). Consequently \((\Dc+\mu)\norm y\le\norm h\) causally. Comparison with \eqref{eq:scalar} gives \eqref{eq:normcomparison}. The smoothing acts on the right side of the equation and requires no time regularity of \(A\).
\end{proof}

\subsection{Spectral convolutions and a time-localized estimate}
Throughout this subsection \(1<\alpha<2\). We use the operators \(G_B,h_B\) defined in \eqref{eq:kernels} for \(B=B^*\ge0\).
We extend the kernels by zero before time zero. The scalar estimates used below are
\begin{equation}\label{eq:ML}
 |E_{\alpha,j}(-x)|\le\frac{C_\alpha}{1+x}\ (j=1,2),
 \qquad |E_{\alpha,\alpha}(-x)|\le\frac{C_\alpha}{(1+x)^2}\quad(x\ge0).
\end{equation}
Indeed the negative-axis expansion has first term \(x^{-1}/\Gamma(\beta-\alpha)\) and remainder \(O(x^{-2})\) for \(E_{\alpha,\beta}(-x)\). For \(\beta=\alpha\) this coefficient vanishes \cite{gkmr}. Bounded \(x\) follow from the defining series. The scalar kernel \(G_\lambda\) has transform \((z^\alpha+\lambda)^{-1}\) for \(\Real z>0\), by termwise transformation for large positive \(z\) and continuation. These facts also give the bounded-operator variation-of-constants formula by iteration on finite intervals.

\Needspace{9\baselineskip}
The spectral theorem gives the causal convolution bound for the three choices of weight used below. To estimate the solution at an observation time \(t\), we also need a weighted version of that bound.

\begin{lemma}[Causal multipliers and localization]\label{lem:mult}
Let \(W=w(B)\) be a nonnegative spectral multiplier, and put \(J(r)=W^2G_B(r)\). The following choices give a causal operator \(\mathcal J\) on \(L^2(\R;H)\), with the indicated upper bound \(k_0\) for its norm:
\begin{equation}\label{eq:choices}
\begin{array}{c|c|c}
 W & \text{spectral hypothesis} & k_0\\ \hline
 I & B\ge bI,\ b>0 & (b\sa)^{-1}\\
 B^{1/2} & B\ge bI,\ b>0 & \sa^{-1}\\
 B(B+\eta I)^{-1/2} & B\ge0,\ \eta>0 & \sa^{-1}.
\end{array}
\end{equation}
In all three cases \(k_1=\int_0^\infty r\norm{J(r)}\dd r<\infty\).
Let \(D(t)\) be a bounded multiplier in time of norm at most \(\rho\), with \(\rho k_0<1\). If \(y=a+\mathcal J(Dy)\) causally on \(t>0\), with \(a,y\in L^2_{\loc}([0,\infty);H)\), then for all sufficiently large \(R\),
\begin{equation}\label{eq:weighted}
 \norm{w_t y}_{L^2(0,t)}\le
 \frac{\norm{w_t a}_{L^2(0,t)}}{1-\rho(k_0+k_1/R)},\qquad
 w_t(s)=(1+|t-s|/R)^{-1}.
\end{equation}
For the first two choices \((1+r/R)\norm{WG_B(r)}\in L^2(0,\infty)\). For the last choice \(\norm{WG_B(r)}=O(r^{\alpha/2-1})\) at zero and \(O(r^{-1})\) at infinity.
\end{lemma}
\begin{proof}
For \(\lambda>0\), \(\Real z\ge0\), elementary minimization in the sector \(|\arg z^\alpha|\le\pi\alpha/2\) gives \(|z^\alpha+\lambda|\ge\lambda\sa\). Use Plancherel with symbol \(w(\lambda)^2/((\ii\xi)^\alpha+\lambda)\). The value at the single frequency \(\xi=0\) on the line is immaterial. For \(z=\ii\xi\) equality in the scalar lower bound occurs at \(|\xi|^\alpha=-\lambda\cos(\pi\alpha/2)\). The last two weights have \(w(\lambda)^2\le\lambda\), including \(w(0)=0\). To identify the kernel and causality, first truncate to a bounded spectral interval away from zero. There \(J\) is integrable and the Fourier multiplier follows from the Laplace formula by letting \(\Real z\downarrow0\). Exhaust the positive spectrum by these intervals. Plancherel and dominated convergence give the strong \(L^2\) limit and preserve causality. In the third case set the operator to zero on \(\ker B\).

For \(r\le1\), \eqref{eq:ML} gives \(\norm{J(r)}\le C r^{\alpha-1}\) in the first case and \(\le C/r\) in the other two. For \(r\ge1\) it gives \(C r^{-1-\alpha}\) in each case: use \(\lambda\ge b\) in the first two and \(w(\lambda)^2\le\lambda^2/\eta\) in the third. This proves the moment bound. For \(WG_B\), the gapped cases give \(O(r^{-1-\alpha})\) at infinity. Near zero the exponents are \(\alpha-1\) and \(\alpha/2-1\), respectively. For the last weight use \(w(\lambda)\le\sqrt\lambda\) at zero time and \(w(\lambda)\le\lambda/\sqrt\eta\) at large times. These bounds prove the asserted integrability since \(\alpha>1\).

Finally \(|w_t(s)/w_t(q)-1|\le |s-q|/R\). On spectral truncations the difference \(w_t\mathcal J v-\mathcal J(w_t v)\) has norm at most \(k_1\norm{w_t v}_2/R\), by Young's inequality with kernel \(r\norm{J(r)}/R\). The uniform bound passes to the limit on inputs supported in \([0,t]\). Applying it with \(v=Dy\) truncated at \(t\), and using causality, gives \eqref{eq:weighted}. On each finite interval the unweighted norm is \(\le k_0\). Hence \(y=a+\mathcal J(Dy)\) also has a unique local \(L^2\) solution, obtained by contraction, and solutions on nested intervals agree.
\end{proof}

\Needspace{9\baselineskip}
Pr\"uss \cite[Chap.~I, Proposition~1.2]{pruss} gives the variation-of-parameters formula for an autonomous Volterra equation. We apply this formula on spectral truncations and pass to the energy space to justify both the reconstruction of \(v\) and the equation for \(Wv\) when the perturbation is defined as a form.

\begin{lemma}[Reconstruction from the energy variable]\label{lem:reconstruct}
Let \(D(t)\) be a strongly measurable operator family with \(\sup_t\norm{D(t)}\le\rho<\infty\). For any choice in \eqref{eq:choices}, consider on a finite interval the equation with reference operator \(-B\), form perturbation \(W D(t) W\), and \(H\)-valued continuous force \(g\). In the form case set \(V_B=D((I+B)^{1/2})\), with its graph norm. For any solution \(v\) satisfying \eqref{eq:int} in \(V_B'\), with \(v\in L^2_{\loc}(V_B)\cap C(H)\), the identities
\begin{align}
 v &= h_B+ G_B*g+(WG_B)*(D y),\qquad y=Wv, \label{eq:reconstruct}\\
 y &= Wh_B+(WG_B)*g+\mathcal J(D y) \label{eq:feedback}
\end{align}
hold on positive time. The same identities apply to integral solutions with bounded perturbation \(W=I\) without an a priori form-space requirement. Conversely, for \(B\ge bI\), \(W=B^{1/2}\) and \(\rho k_0<1\), data \(x_0\in D(B^{1/2}),x_1\in H\) give a unique variational solution in this class.
\end{lemma}
\begin{proof}
Apply \(\ind_{[0,N]}(B)\) to the integral identity. The projection extends from \(V_B'\) into \(H\) for fixed \(N\). It commutes with \(B,W\). The forcing on its range is the sum of the projected \(g\) and \(W\ind_{[0,N]}(B)D y\). The bounded-operator formula gives \eqref{eq:reconstruct} with this projection on both sides. On compact intervals \(WG_B\) is square integrable in operator norm by Lemma~\ref{lem:mult}. The projected terms therefore converge in \(H\) at each time by Cauchy--Schwarz and strong convergence of spectral projections on the input. Convolution of local \(L^2\) inputs with this kernel is continuous in \(H\), by continuity of translations in \(L^2\) after truncation in time. Multiplying the projected identity by \(W\), then using the strong multiplier limit, gives \eqref{eq:feedback} in local \(L^2\). If \(Wh_B\) has not yet been shown to be in \(L^2\) at the origin, the projected identity proves it: the other three terms converge there in \(L^2\), and \(Wh_B(t)\) exists for each \(t>0\) by \eqref{eq:ML}. For an integral solution with \(W=I\) the same projection argument works directly in \(H\) with \(Bv\) locally integrable.

For the converse, \(B^{1/2}h_B\) is locally square integrable, since its position term is bounded by \(C\norm{B^{1/2}x_0}\) and its velocity term by \(Ct^{1-\alpha/2}\norm{x_1}\). Solve \eqref{eq:feedback} on nested time intervals by Lemma~\ref{lem:mult}. Define \(v\) by \eqref{eq:reconstruct}. Then \(v\in C(H)\), and the truncated identities and closedness give \(B^{1/2}v=y\) almost everywhere. On every bounded interval convergence of the spectral truncations in \(L^2(V_B)\) gives convergence of \(Bv\) and \(WDy\) in the projected equations in \(L^2(V_B')\). Convolution with \(g_\alpha\) is bounded on that local space by Young's inequality. Passing to the limit gives the variational integral identity with the prescribed data. Conversely every such solution obeys \eqref{eq:feedback} and is unique by contraction and reconstruction.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Reduction to a fixed form and attraction of the forced profile}
We compare each energy form with a rescaled period average. This choice of reference form yields the relative bound \(\tanh(\ell T/4)\).

\begin{lemma}[Averaging the energy forms]\label{lem:formred}
Under the hypotheses of Theorem~\ref{th:form}, all kernels coincide. On their orthogonal complement there are \(B=B^*\ge bI>0\) and a strongly measurable \(T\)-periodic family \(D_t=D_t^*\) such that the closed form of \(-A(t)\) has the common domain \(D(B^{1/2})\) there and equals
\begin{equation}\label{eq:formrep}
 q_t(v,w)=\ip{(I-D_t)B^{1/2}v}{B^{1/2}w},\qquad
 \sup_t\norm{D_t}\le\tanh(\ell T/4)<\sa .
\end{equation}
\end{lemma}
\begin{proof}
For \(x\in D\), \(q_t[x]=-\ip{A(t)x}{x}\ge0\). The scalar differential inequality \(|q_t'[x]|\le\ell q_t[x]\) gives by integration
\(e^{-\ell d_T(t,s)}q_t[x]\le q_s[x]\le e^{\ell d_T(t,s)}q_t[x]\),
where \(d_T\) is distance on the circle of length \(T\). In particular a zero at one time is a zero at every time. On the operator domain, zero energy is equivalent to membership in the kernel. This proves kernel invariance. Restrict to \(K^\perp\). The restricted operator domains are common and are form cores by spectral truncation. Equivalence of the form norms on the core, followed by completion, gives the same form domain for every \(t\). The inequalities extend to that domain. Continuity in \(t\) of matrix elements follows by uniform approximation from the core and polarization.

Let \(\bar q=T^{-1}\int_0^T q_s\dd s\) there. For \(h=\ell T/2>0\), averaging the two exponentials at fixed \(t\) gives
\begin{equation}\label{eq:formbounds}
 m_0\bar q\le q_t\le M_0\bar q,\qquad
 m_0=h/(e^h-1),\quad M_0=h/(1-e^{-h}).
\end{equation}
At \(h=0\) use \(m_0=M_0=1\). By equivalence with \(q_0\), the mean is a closed form. Let \(B\) represent \((m_0+M_0)\bar q/2\) by the representation theorem for closed positive forms \cite[Chap.~VI, Theorem~2.1]{kato}. The gap \eqref{eq:spec} gives \(B\ge bI>0\). Pull \(q_t\) back by \(B^{-1/2}\) to a bounded form on \(K^\perp\). Its representing operator lies between \(2m_0I/(m_0+M_0)\) and \(2M_0I/(m_0+M_0)\). Its difference from \(I\) gives \eqref{eq:formrep}, since \((M_0-m_0)/(M_0+m_0)=\tanh(h/2)\). Matrix elements are continuous. Strong measurability follows from separability. The construction is periodic.
\end{proof}

\Needspace{9\baselineskip}
Keyantuo and Lizama \cite{keyantuo} characterized well-posedness for autonomous time-fractional equations on the circle by operator-valued Fourier multipliers. Here the multiplier yields a periodic profile for a varying form. To prove attraction on the half-line we estimate the contribution of the omitted past.

\begin{lemma}[A periodic solution in the stable component]\label{lem:per}
Suppose \(B=B^*\ge bI>0\), \(W=B^{1/2}\), \(D_t\) is a strongly measurable periodic family with \(\sup_t\norm{D_t}<\sa\), and \(g:\R\to H\) is continuous and \(T\)-periodic. For any half-line solution admitting \eqref{eq:reconstruct}--\eqref{eq:feedback}, there is a common \(p_s\in C(\R;H)\), \(T\)-periodic and independent of the data, such that \(\norm{v(t)-p_s(t)}\to0\).
\end{lemma}
\begin{proof}
Let \(\nu_n=2\pi n/T\). On the time circle, define \(\mathcal J_{\rm per}\) by the symbol \(B((\ii\nu_n)^\alpha+B)^{-1}\), using \(I\) at \(n=0\). By Parseval and Lemma~\ref{lem:mult} its norm on periodic \(L^2\) is at most \(\sa^{-1}\). Therefore the equation
\begin{equation}\label{eq:periodenergy}
     y_p=\mathcal J_{\rm per}\big(D_\cdot y_p+B^{-1/2}g\big)
\end{equation}
has a unique \(L^2(0,T;H)\) solution. For a periodic function \(\phi\), write \(K*_{\rm per}\phi(t)=\int_0^\infty K(r)\phi(t-r)\dd r\) when this integral is defined. On setting \(p_s=B^{-1/2}y_p\), the Fourier coefficients in \eqref{eq:periodenergy} give
\begin{equation}\label{eq:perrec}
 p_s=G_B*_{\rm per}g + (WG_B)*_{\rm per}(D_\cdot y_p).
\end{equation}
Indeed both kernels have integrable tails of order \(r^{-1-\alpha}\). Their periodizations \(\sum_{j\ge0}K(r+jT)\), \(0<r<T\), converge in \(L^2\): the first term is locally square integrable, and the remaining terms converge by the tail bound. The Fourier coefficients of the periodic convolution thus have the asserted symbols. Translation continuity in \(L^2\) gives a continuous representative of \(p_s\).

Put \(\phi=D_\cdot y_p+B^{-1/2}g\), extended periodically to \(\R\). For \(t>0\) let \(r_-(t)\) denote the past contribution to \(\mathcal J_{\rm per}\phi(t)\) from times \(s<0\). For \(t\ge1\) it is the integral of \(J(t-s)\phi(s)\) over \(s<0\), of norm \(O(t^{-\alpha})\): on successive periods use the fixed \(L^1\) norm of \(\phi\) and sum \(C(t+jT)^{-1-\alpha}\). For \(0<t<1\), the contribution of \(-T<s<0\) is \(L^2\) by the line multiplier bound. The rest is bounded by the same period summation with a positive separation from zero. The splitting
\(y_p=\mathcal J(\phi\ind_{(0,\infty)})+r_-\) on positive time follows first on bounded spectral truncations by splitting the causal integral. On finite time intervals the first term converges by Lemma~\ref{lem:mult}, the periodic term by Parseval, and the separated tail by dominated convergence. Thus \(r_-\in L^2(0,\infty;H)\).

With \(z=Wv-y_p\), \eqref{eq:feedback} gives \(z=Wh_B-r_-+\mathcal J(D_\cdot z)\) on the half-line, in the causal convention. The term \(Wh_B\) is locally \(L^2\) by Lemma~\ref{lem:reconstruct} and tends to zero: for large \(t\), the gap and \eqref{eq:ML} bound it by \(C(t^{-\alpha}\norm{x_0}+t^{1-\alpha}\norm{x_1})\). For any locally square integrable function tending to zero, \(\norm{w_t a}_{L^2(0,t)}\to0\), since \(w_t\to0\) on compact intervals and \(\int_0^t w_t^2\le R\). The same limit holds for every global \(L^2\) function by dominated convergence. Apply \eqref{eq:weighted} to deduce \(\norm{w_t z}_{L^2(0,t)}\to0\).

Subtract \eqref{eq:perrec} from \eqref{eq:reconstruct}. The free term \(h_B\) tends to zero by the gap. The omitted past integrals for \(G_B*g\) and \(WG_B*(D_\cdot y_p)\) tend to zero by the period summation above. The remaining convolution at time \(t\) is bounded by
\begin{equation}\label{eq:ptwise}
  \sup_s\norm{D_s}\,
  \big\|(1+r/R)\norm{WG_B(r)}\big\|_{L^2_r(0,\infty)}
  \norm{w_t z}_{L^2(0,t)} .
\end{equation}
Lemma~\ref{lem:mult} makes the first norm finite. This proves attraction, including \(g=0\), for which the unique profile is zero.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Low-frequency comparison without a spectral gap}
To control the perturbation near zero spectral frequency, we factor its form through \(L(L+\eta I)^{-1/2}\) on both sides.

\begin{lemma}[A factorization at zero frequency]\label{lem:factor}
Under \eqref{eq:lowhyp} and the hypotheses of Theorem~\ref{th:lowmass}, set \(C_t=A(t)-A(0)\). For sufficiently small \(\eta>0\) and \(W=L(L+\eta I)^{-1/2}\), there are bounded self-adjoint \(N_t\), strongly measurable and periodic, such that
\begin{equation}\label{eq:factor}
 \ip{C_t x}{z}=\ip{N_t Wx}{Wz}\quad(x,z\in D),\qquad
 \sup_t\norm{N_t}\le d+\eta M<\sa .
\end{equation}
Moreover every homogeneous integral solution with the same data as \(h_L\) satisfies
\begin{equation}\label{eq:error}
         \norm{u(t)-h_L(t)}=O(t^{1-\alpha}\log(2+t)).
\end{equation}
\end{lemma}
\begin{proof}
The first inequality in \eqref{eq:lowhyp} gives \(C_t\ker L=0\). By symmetry, \(\ip{C_t x}{z}\) descends to a Hermitian form on \(\Ran L\), with arguments \(Lx,Lz\). Its diagonal bound in \eqref{eq:lowhyp} extends it, by polarization and rescaling, to a bounded form on \(\overline{\Ran L}\). Its representing self-adjoint operator \(S_t\) has norm at most \(M\) by the diagonal bound. Extend it by zero on \(\ker L\). For \(x,z\in D\), \(\ip{S_tLx}{Lz}=\ip{C_t x}{z}\) gives \(S_tLx\in D(L^*)=D(L)\) and \(LS_t Lx=C_t x\). Since \(\norm{C_t x}\le d\norm{Lx}\), closedness extends \(LS_t\) to all of \(H\) with norm \(\le d\). Its adjoint extends \(S_tL\) with the same bound.

Put \(P=L+\eta I\) and choose \(\eta>0\) with \(d+\eta M<\sa\). Both \(PS_t\) and \(S_tP\) have bounded extensions of norm at most \(d+\eta M\). The half-power estimate on bounded spectral truncations is the interpolation inequality in \cite[eq.~(30)]{kittaneh}. For completeness, apply the three-lines theorem to matrix elements of \(P^z S_t P^{1-z}\) (with both arguments spectrally truncated). On \(\Real z=0,1\), imaginary powers are unitary and give the two endpoint bounds. At \(z=1/2\) pass by density to the bounded operator \(N_t\) representing \(P^{1/2}S_tP^{1/2}\). This proves \eqref{eq:factor} since \(P^{1/2}Wx=Lx\). Measurability follows first on the range of \(L\) for matrix elements of \(S_t\), by continuity of \(C_t x\), then by density for \(N_t\) using spectral cutoffs and separability.

For an integral solution, \((1-d)\norm{Lu}\le\norm{A(t)u}\) almost everywhere. Thus \(\int_0^a\norm{L^{1/2}u}^2\le\sup_{[0,a]}\norm u\,\int_0^a\norm{Lu}<\infty\). Lemma~\ref{lem:reconstruct} applies with \(B=L,\ D_t=N_t,\ g=0\). In particular \(Wh_L\in L^2_{\loc}\) and \(y=Wu\) satisfies \eqref{eq:feedback}. For \(t\ge1\), use \(w(\lambda)\le\lambda/\sqrt\eta\) and \eqref{eq:ML} to obtain
\(\norm{Wh_L(t)}\le C(t^{-\alpha}\norm{x_0}+t^{1-\alpha}\norm{x_1})\).
Write \(p=\alpha-1\in(0,1)\). On \([0,t/2]\) the squared weighted norm is bounded by \(Ct^{-2}(1+\int_1^{t/2}s^{-2p}\dd s)=O(t^{-2p})\). On \([t/2,t]\) the squared norm is at most \(Ct^{-2p}\int_0^t w_t^2\). From \eqref{eq:weighted} we obtain \(\norm{y}_{L^2(t-1,t)}=O(t^{-p})\).

Finally \(u-h_L=(WG_L)*(N_\cdot y)\). The last unit interval gives \(O(t^{-p})\) by local square integrability of \(WG_L\). On earlier intervals within \([t/2,t-1]\), the \(O(1/r)\) bound of Lemma~\ref{lem:mult} gives a total \(O(t^{-p}\sum_{j\le t}j^{-1})\). On \([0,t/2]\) the kernel is \(O(1/t)\), while summing the unit-interval \(L^1\) norms of \(y\) costs \(O(1+\sum_{j\le t/2}j^{-p})=O(t^{1-p})\). These three bounds prove \eqref{eq:error}.
\end{proof}

\Needspace{9\baselineskip}
It remains to determine when the frozen velocity term is bounded and when it converges strongly to zero.

\begin{lemma}[Spectral mass of the velocity]\label{lem:mass}
Let \(1<\alpha<2\). For \(L=L^*\ge0\), let \(P=P_{\ker L}\), \(F(r)=\norm{\ind_{[0,r]}(L)x_1}^2\), and \(H_1(t)=tE_{\alpha,2}(-t^\alpha L)x_1\). Then \(H_1\) is bounded if and only if \(F(r)=O(r^{2/\alpha})\), and \(H_1(t)\to0\) strongly if and only if \(F(r)=o(r^{2/\alpha})\), as \(r\downarrow0\). If bounded, \(H_1(t)\rightharpoonup0\) and \(\norm{H_1(t+h)-H_1(t)}\to0\) for every \(h>0\). Also \(E_{\alpha,1}(-t^\alpha L)x_0\to Px_0\) strongly.
\end{lemma}
\begin{proof}
The last claim follows by spectral dominated convergence using \eqref{eq:ML}. Since \(E_{\alpha,2}(0)=1\), there are \(a,c>0\) such that \(\norm{H_1(t)}^2\ge c t^2 F(a t^{-\alpha})\). This proves both necessary bounds. For sufficiency, bound the integral over \([0,t^{-\alpha}]\) by \(Ct^2F(t^{-\alpha})\), and over \((2^jt^{-\alpha},2^{j+1}t^{-\alpha}]\), \(j\ge0\), by
\begin{equation}\label{eq:shell}
           C t^2 2^{-2j} F(2^{j+1}t^{-\alpha}).
\end{equation}
A bound \(F(r)\le C' r^{2/\alpha}\) near zero extends to all \(r>0\) by \(F(r)\le\norm{x_1}^2\). Thus \eqref{eq:shell} is dominated by a summable constant multiple of \(2^{j(2/\alpha-2)}\). For little-\(o\) each fixed shell contribution tends to zero, and dominated convergence applies to the sum.

If \(H_1\) is bounded then \(Px_1=0\). On spectrum \(\lambda\ge\varepsilon>0\) its norm is \(O(t^{1-\alpha}/\varepsilon)\). Against any test vector in \((\ker L)^\perp\), approximate that vector by the corresponding spectral truncations to deduce weak convergence to zero. On the kernel the scalar product is zero already. Termwise differentiation in the scalar series gives \(\partial_t[tE_{\alpha,2}(-t^\alpha\lambda)]=E_{\alpha,1}(-t^\alpha\lambda)\). The boundedness in \eqref{eq:ML} permits integration of this identity in the spectral representation. Since \(E_{\alpha,1}(-t^\alpha L)x_1\to Px_1=0\), integration over \([t,t+h]\) proves the assertion on increments.
\end{proof}

\Needspace{11\baselineskip}
\section{Proofs of the main results}\label{sec:proofs}
\subsection{Rigidity at noninteger orders}

\prf{Theorem}{th:rigid}
If the solution is eventually \(T\)-periodic, domain periodicity makes \(A(\cdot)u+f\) eventually \(T\)-periodic almost everywhere. Lemma~\ref{lem:branch} makes it zero and gives \(u=P_x=x_0\) for all times. Equality of polynomial coefficients gives the higher-data conditions. A constant is periodic and a periodic function is eventually periodic. Conversely the constant specified by \eqref{eq:eqm} satisfies \eqref{eq:int} on the entire half-line, including the interval before the coefficients begin to repeat.
\end{proof}

\prf{Corollary}{cor:rigid}
Apply Theorem~\ref{th:rigid} with zero force. The equilibrium relation becomes \(x_0\in\ker A(t)\) almost everywhere.
\end{proof}

\subsection{Homogeneous subdiffusion}

\prf{Theorem}{th:gaplow}
Self-adjointness gives \(PA(t)x=0\) on the operator domain, so \(Pu(t)=Px_0\) by \eqref{eq:int}. Since \(Px_0\in K\subset D(A(t))\), \(v=u-Px_0\) solves the homogeneous equation in \(K^\perp\), where the spectral theorem gives \(\Real\ip{A(t)v}{v}\le-\mu\norm v^2\). For \(\alpha<1\), the zero extension satisfies \(\Dc v_+=(A v)_++k(I-P)x_0\). Apply \eqref{eq:normcomparison} and \(r_\mu*k=e_\mu\). Continuity extends the estimate to all times. At \(\alpha=1\) the path is locally absolutely continuous by \eqref{eq:int}, and \((\norm v^2)'\le-2\mu\norm v^2\) almost everywhere. This gives \eqref{eq:gaplow} since \(E_1(-\mu t)=e^{-\mu t}\).
\end{proof}

\prf{Theorem}{th:incr}
Extend \(u\) by zero, writing \(U=u_+\), and let \(\tau_T U(t)=U(t-T)\). Lemma~\ref{lem:energy} applied to \(U\) with \(h=kx_0\) gives \(\norm u\le\norm{x_0}\). For \(Y=U-\tau_T U\), periodicity and the causal derivative give \(\Dc Y=A(t)Y+(k-\tau_Tk)x_0\). By \eqref{eq:normcomparison}, \(\norm Y\le (g_\alpha*|k-\tau_Tk|)\norm{x_0}\). The signed convolution equals zero after \(T\), by \(g_\alpha*k=\ind_{(0,\infty)}\). Its input is nonnegative on \((0,T)\) and negative thereafter. Thus for \(t>0\)
\begin{equation}\label{eq:incrementproof}
 \norm{u(t+T)-u(t)}
 \le 2\norm{x_0}\int_0^T g_\alpha(t+T-s) k(s)\dd s
 \le \frac{2 T^{1-\alpha}t^{\alpha-1}}{\Gamma(\alpha)\Gamma(2-\alpha)}
        \norm{x_0}.
\end{equation}
Use the reflection formula for \(\Gamma\). The inequalities extend from almost every \(t>0\) by continuity.
\end{proof}

\prf{Theorem}{th:avg}
The spectral theorem gives \(0\le Q(t)\le I\), \(\ker Q(t)=\ker A(t)\), and \(\ip{Q(t)x}{x}\le-\ip{A(t)x}{x}\) on \(D(A(t))\). A zero of the averaged nonnegative quadratic form is a zero at every time, by strong continuity. Hence \(\ker\bar Q=K\). Projection onto \(K\) in \eqref{eq:int} gives \(P_Ku=P_Kx_0\). Put \(v=u-P_Kx_0\), \(E=\norm v^2\), \(E_0=\norm{(I-P_K)x_0}^2\). This \(v\) solves the homogeneous equation, and \(E\) is bounded by Theorem~\ref{th:incr}.

By Lemma~\ref{lem:energy}, \(\Dc(E_+-E_0\ind_{(0,\infty)})+G\le0\), where for \(t>0\)
\begin{equation}\label{eq:loss}
 G(t)=2\ip{Q(t)v(t)}{v(t)}
 +\frac{\alpha}{\Gamma(1-\alpha) T^{1+\alpha}}
    \int_{\max(0,t-T)}^t\norm{v(t)-v(s)}^2\dd s .
\end{equation}
Adding \(E\) to both sides and using \(r_1\) for comparison gives
\begin{equation}\label{eq:avgcomp}
        E(t)+(r_1*G)(t)\le e_1(t)E_0+(r_1*E)(t).
\end{equation}
All terms are continuous on \(t>0\) by boundedness, strong continuity of \(Q\), and local convolution, so \eqref{eq:avgcomp} holds there pointwise. Let \(L_0=\limsup_{t\to\infty}E(t)\), and take \(t_n\to\infty\) with \(E(t_n)\to L_0\). Since \(r_1>0\) has integral one, \(\limsup(r_1*E)(t_n)\le L_0\) by splitting off bounded early times. Positivity in \eqref{eq:avgcomp} gives \((r_1*G)(t_n)\to0\) and \((r_1*E)(t_n)\to L_0\).

On \(I_n=[t_n-2T,t_n-T]\), \(r_1(t_n-s)\) has a fixed positive lower bound by \eqref{eq:density}. Thus \(\int_{I_n}G\to0\). Also \((r_1*(E-L_0)_+)(t_n)\to0\), because \((E-L_0)_+\to0\). Since \((r_1*E)(t_n)\to L_0\) and \(\int_0^{t_n}r_1\to1\), the corresponding convolution of \((L_0-E)_+\) tends to zero as well. It follows that \(T^{-1}\int_{I_n}E\to L_0\). For \(y_n=T^{-1}\int_{I_n}v\), the identity
\begin{equation}\label{eq:variance}
 \int_{I_n}\norm{v(s)-y_n}^2\dd s=
 \frac1{2T}\int_{I_n}\int_{I_n}\norm{v(s)-v(q)}^2\dd q\dd s
\end{equation}
and the second term of \eqref{eq:loss} imply that the variance tends to zero: half the double integral runs over \(q\le s\), with \(s-q\le T\). Consequently \(y_n\in K^\perp\) and \(\norm{y_n}^2\to L_0\). In the first term of \eqref{eq:loss} we may replace \(v(s)\) by \(y_n\) in the period integral with error \(o(1)\), by Cauchy--Schwarz, \(\norm Q\le1\), and boundedness. Periodicity gives \(\ip{\bar Q y_n}{y_n}\to0\). Under the assumed gap of \(\bar Q\), this forces \(L_0=0\).

For the uniqueness assertion assume a profile \(p\) exists without a gap for \(\bar Q\). Pass to a subsequence along which \(t_n\bmod T\) converges. On translating \(I_n\) to \([0,T]\), the functions \(v\) converge uniformly to a translate of \(p-P_Kx_0\). By \eqref{eq:variance} the limiting function has zero variance. It is a constant \(y=\lim y_n\) in \(K^\perp\) and \(\ip{\bar Qy}{y}=0\), so \(y\in K\) as well. This gives \(p=P_Kx_0\).
\end{proof}

\prf{Corollary}{cor:compact}
The period average of the resolvents is compact as a norm limit of Riemann sums. Thus \(\bar Q\) is the identity minus a compact self-adjoint operator. On \((\ker\bar Q)^\perp\) its spectrum stays away from zero: nonzero eigenvalues of a compact operator can accumulate only at zero, whereas here a failure of the gap would require accumulation at one. Apply Theorem~\ref{th:avg}.
\end{proof}

\subsection{The stability threshold and the rotating example}

\prf{Counterexample}{ex:rotate}
Let \(H=L^2(\T;\C^2)\), \(\T=\R/(2\pi\Z)\), \(D=H^2(\T;\C^2)\). For \(\omega>0\) and \(0<b<1\), use
\begin{equation}\label{eq:rotate}
 M(\theta)=\begin{pmatrix}\cos\theta&\sin\theta\\ \sin\theta&-\cos\theta\end{pmatrix},
 \qquad A(t)=\partial_\xi^2 I-I+bM(2\omega t).
\end{equation}
This family is analytic from time to \(\LL(D,H)\) and periodic with period \(\pi/\omega\). The matrix before multiplication by \(b\) has eigenvalues \(1,-1\). Spatial Fourier series give the fixed spectrum \(\{-k^2-1\pm b:k\in\Z\}\), with gap \(1-b\).

On spatial constants with values in \(\R^2\), identify \((x,y)\) with \(w=x+\ii y\). Then \(M(2\omega t)\) acts by \(w\mapsto e^{2\ii\omega t}\bar w\). The scalar real-linear Volterra equation has a unique global solution for all data: on \([0,S]\) the \(j\)th iterate of its integral part has norm at most \((1+b)^j S^{j\alpha}/\Gamma(1+j\alpha)\), by convolution of the \(g_\alpha\)'s. Pick \(0<\arg z<\pi/2\) so that \(\pi/2<\alpha\arg z<\pi\), possible for every \(\alpha>1\). With \(|z|\) positive and small, \(b=|1+z^\alpha|\) lies strictly between zero and one. Set \(\omega=\operatorname{Im}z\) and \(1+z^\alpha=b e^{\ii\theta}\). Choose the initial position \(w_0=z^{1-\alpha}e^{\ii\theta/2}\) and all higher data zero. If the solution were bounded, its Laplace transform would exist at \(z\). Because \(z-2\ii\omega=\bar z\), the transformed equation would be
\begin{equation}\label{eq:linereal}
       b\big(e^{\ii\theta}\widehat w(z)-\overline{\widehat w(z)}\big)
           =z^{\alpha-1}w_0=e^{\ii\theta/2}.
\end{equation}
The left side lies in \(\ii e^{\ii\theta/2}\R\). This contradiction proves unboundedness for the original operator equation.
\end{proof}

\prf{Theorem}{th:sharp}
Fix \(S>0\) and set \(d_S=\sup_{0\le t\le S}\norm{C(t)}\). The spectral theorem and \eqref{eq:ML} give \(h_B\in C([0,S];H)\) and \(\norm{G_B(r)}\le M_\alpha r^{\alpha-1}\). The map \(Kv=G_B*(Cv)\) preserves \(C([0,S];H)\) by strong continuity of the spectral kernels at positive times and local integrability of this bound. Iterating on that space gives
\[
 \norm{K^n}\le
\frac{(d_S M_\alpha\Gamma(\alpha))^n S^{n\alpha}}{\Gamma(1+n\alpha)} .
\]
The Neumann series for \((I-K)^{-1}\) converges on each finite interval. Uniqueness makes these solutions consistent as \(S\) increases, yielding a global mild solution for every \(x_0,x_1\in H\). Every integral solution satisfies \eqref{eq:mild} by Lemma~\ref{lem:reconstruct} with \(W=I\).

\emph{Decay.} Suppose \eqref{eq:sharp} holds and put \(p=\alpha-1\in(0,1)\). The gap and \eqref{eq:ML} give \(\|h_B(s)\|\le C_0(1+s)^{-p}\). Fix \(R\) large enough for \eqref{eq:weighted} with \(W=I\) and \(\rho=d\). On \([0,t/2]\) we have \(w_t(s)\le2R/t\), and on \([t/2,t]\) the free trajectory is bounded by \(C(1+t)^{-p}\). Since \(\int_0^t w_t^2\le R\), for \(t\ge2\) we obtain
\[
 \|w_t h_B\|_{L^2(0,t)}^2\le C_R\left[t^{-2}\int_0^{t/2}(1+s)^{-2p}\dd s+(1+t)^{-2p}\right]
 =O(t^{-2p}).
\]
The last bound holds also at \(p=1/2\), where the integral grows logarithmically. Estimate \eqref{eq:weighted} gives \(\|w_tu\|_{L^2(0,t)}=O(t^{-p})\). Cauchy--Schwarz now yields
\[
 \|(G_B*(Cu))(t)\|\le d\,\big\|(1+r/R)\,\norm{G_B(r)}\big\|_{L^2_r(0,\infty)}
                      \|w_tu\|_{L^2(0,t)}=O(t^{-p})
\]
by Lemma~\ref{lem:mult}. Adding \(h_B(t)\) proves the estimate. For \(B=\mu I\), \(C=0\), \(x_0=0\) and \(x_1\ne0\), the negative-axis expansion gives
\(t^{\alpha-1}u(t)\to x_1/(\mu\Gamma(2-\alpha))\). This proves optimality of the rate. For the torus application take \(B=-\Delta+(M+m)I/2\) and \(C(t)=(M+m)I/2-V(t)\).

\emph{Sharpness.} Use the same two-component torus and \(M\) as in \eqref{eq:rotate}. Fix \(\omega>0\), set \(\theta=\pi\alpha/2\), \(\varphi=\theta-\pi/2\), \(a=-\omega^\alpha/\cos\theta>0\), \(b=a\sin\theta\), and take \(B=-\partial_\xi^2 I+aI,\ C(t)=bM(2\omega t)\). Then \(\inf\sigma(B)=a\) and \(\sup\norm C=b=a\sa\). On spatial constants use \(w_0=e^{-\ii\varphi/2}\) and \(w_1=0\). The solution exists by the same iteration. Suppose it tends to zero. For real \(z>0\) let \(V(z)\) be the Laplace transform of \(e^{-\ii\omega t}w(t)\). Set \(q_\pm=a+(z\pm\ii\omega)^\alpha\), \(d_+=(z+\ii\omega)^{\alpha-1}w_0\), \(d_-=\bar d_+\). Transforming the equation for \(w\) at \(z+\ii\omega\) gives \(q_+V-b\bar V=d_+\). Its conjugate gives the second equation and hence
\begin{equation}\label{eq:critical}
         (q_+q_--b^2)V=q_-d_++b d_- .
\end{equation}
At \(z=0\), \(q_+=b e^{\ii\varphi}\) and \(q'_+=\alpha\omega^{\alpha-1}e^{\ii\varphi}\). The denominator has a simple zero with derivative \(2\alpha b\omega^{\alpha-1}\). The right side at zero is \(2b\omega^{\alpha-1}w_0\). Thus \(zV(z)\to w_0/\alpha\ne0\). Yet \(e^{-\ii\omega t}w(t)\to0\) implies \(zV(z)\to0\), by splitting the Laplace integral at a fixed large time. The failure of decay at equality establishes the claimed uniform optimality.
\end{proof}

\smallskip\noindent\emph{Mild versus integral data.}
On \(H=\ell^2(\N)\) take \(Be_n=2^ne_n\), \(C=0\), \(x_{0,n}=1/n\) and \(x_1=0\). The mild solution has coordinates \(u_n(t)=E_{\alpha,1}(-2^nt^\alpha)/n\). Continuity of \(E_{\alpha,1}\) at zero gives \(c>0\) such that \(|u_n(t)|\ge1/(2n)\) on \([0,c\,2^{-n/\alpha}]\). For sufficiently large \(n\),
\[
  \int_0^1\norm{Bu(t)}\dd t\ge \frac{c}{2n}\,2^{n(1-1/\alpha)} .
\]
The lower bound tends to infinity. Hence the mild trajectory supplied by Theorem~\ref{th:sharp} for these data lies outside the integral class \eqref{eq:int}.

\subsection{Form variation and the low-frequency criterion}

\prf{Theorem}{th:form}
Use Lemma~\ref{lem:formred}. On \(K^\perp\) put \(v=(I-P_K)u\). On \(K\), the integral equation gives \(P_Ku=P_Kx_0+tP_Kx_1\). For an integral solution, \(v\) belongs locally to the form class because \(\norm{B^{1/2}v}^2\le (1-\sup\norm{D_t})^{-1}q_t[v]\) and \(q_t[v]\le\norm{A(t)u}\norm v\) almost everywhere. The form acts measurably here: on the common form domain the time dependence follows from Lemma~\ref{lem:formred}, and the energy norm of a measurable path is obtained by fixed spectral truncation. Lemmas~\ref{lem:reconstruct} and \ref{lem:per} with \(g=0\) give \(v(t)\to0\). This proves \eqref{eq:drift} and its boundedness consequences.

On \(K^\perp\) the domain of \(B^{1/2}\) is precisely the restricted domain of \((-A(0))^{1/2}\). For the prescribed energy data the converse part of Lemma~\ref{lem:reconstruct} constructs the unique variational solution there. Adding the explicit affine kernel component constructs the full variational solution. Projection proves its uniqueness and gives the same asymptotics.
\end{proof}

\prf{Theorem}{th:lowmass}
The kernels of \(L\) and \(-A(t)\) coincide, since \(C_t\) vanishes on \(\ker L\) and \(\norm{A(t)x}\ge(1-d)\norm{Lx}\). By Lemma~\ref{lem:factor}, \(u-h_L\to0\) even for trajectories that are unbounded. Thus boundedness, convergence to a profile and vanishing increments can be checked on \(h_L\). Lemma~\ref{lem:mass} characterizes boundedness and convergence of its velocity component. When bounded, \(h_L(t)\rightharpoonup Px_0\). If a strong periodic profile exists, evaluating at \(t=nT+s\) for every \(s\) shows it must equal \(Px_0\). Its existence is therefore equivalent to strong convergence of the velocity component to zero, which is exactly the little-\(o\) condition. Under the big-\(O\) condition the increments of the velocity component vanish for every \(h>0\). The position component converges, so its increments vanish too. This proves the asymptotic assertions.

By Corollary~\ref{cor:rigid}, an eventually periodic solution is constant and has zero higher data. Its value must lie in the common kernel. Conversely those data give the constant solution. Uniqueness among existing integral solutions follows by applying \eqref{eq:feedback} with zero data to the difference: contraction gives zero energy variable, and \eqref{eq:reconstruct} then gives zero difference.
\end{proof}

\subsection{Subdiffusion with periodic forcing}

\prf{Theorem}{th:forcedlow}
In the proof of \eqref{eq:incrementproof}, the equation for \(Y\) now contains \(f\ind_{(0,T)}\). Its contribution at \(t+T\) is at most \(g_\alpha(t)\int_0^T\norm{f(s)}\dd s\). This proves the first assertion.

Suppose \(\mu>0\). Apply Lemma~\ref{lem:energy} to \(U\) with \(h=kx_0+f_+\), and use \eqref{eq:scalar} to obtain \(\norm u\le e_\mu\norm{x_0}+(1-e_\mu)\norm f_\infty/\mu\le b\). Fix \(\tau=nT\). Splitting \(k*(u-x_0)_+\) at \(\tau\) and differentiating the part supported in \([0,\tau]\) at time \(t+\tau\) gives for \(w(t)=u(t+\tau)-u(t)\)
\begin{equation}\label{eq:history}
 \Dc w_+=A(t)w+h_\tau,\qquad
 h_\tau(t)=-\int_0^\tau k'(t+\tau-s)[u(s)-x_0]\dd s .
\end{equation}
Indeed \(w=(u(\cdot+\tau)-x_0)-(u-x_0)\). The derivatives of the full histories differ by \(A(t)w\), since the forces agree. Both convolutions restricted to positive time vanish at zero before differentiation, so the displayed causal identity has no boundary atom. Because \(-k'\ge0\), \(\norm{h_\tau(t)}\le2b(k(t)-k(t+\tau))\le2bk(t)\). Comparison now gives \(\norm{u(t+nT)-u(t)}\le2b e_\mu(t)\) for all \(t>0\), uniformly in \(n\).

Putting \(t=jT+s\), \(0\le s\le T\), gives the uniform Cauchy condition for \(u(jT+\cdot)\). The limit has matching endpoints, hence defines a continuous periodic function. Taking \(n\to\infty\) for each \(t\) yields \eqref{eq:forcedlow}, also at zero by continuity. For two solutions, the difference has zero force and its norm is bounded by \(e_\mu(t)\) times the initial distance, so their profiles agree. At \(\mu=0\) comparison still gives uniqueness for equal data. Theorem~\ref{th:rigid} and uniqueness now give the asserted characterization of exact and eventual periodicity.
\end{proof}

\prf{Theorem}{th:classlow}
Write \(P=P_K\) and \(Q=I-P\). The gap gives \(\mathcal R=K^\perp\) by the spectral theorem. Since \(P H\subset D(A(t))\) and \(PA(t)=0\) on \(D(A(t))\), both projections preserve the integral equation. On \(K^\perp\) the family is strictly dissipative. Theorem~\ref{th:forcedlow} gives a profile for \(Qu\) depending only on the family and on \(Qf\).

On \(K\) set \(b=Pf\), \(\bar b=PF_0/T\) and \(b_0=b-\bar b\). Then
\begin{equation}\label{eq:neutralone}
 Pu(t)=Px_0+\bar b\,t^\alpha/\Gamma(1+\alpha)+I^\alpha b_0(t).
\end{equation}
By Lemma~\ref{lem:primitive} the last term has a continuous periodic profile. Consequently \(Pu\) is bounded exactly when \(PF_0=0\), equivalently \(F_0\in\mathcal R\). Under that condition the profiles of \(Pu\) and \(Qu\) add to a profile of \(u\). Convergence to a periodic profile implies \(S\)-asymptotic periodicity, which includes boundedness. This proves the stated equivalences. When \(K=\{0\}\), the attracting profile on \(K^\perp\) is the full profile. Theorem~\ref{th:rigid} identifies the exact repetitions, and uniqueness for equilibrium data follows from the comparison estimate for two solutions in Theorem~\ref{th:forcedlow}.
\end{proof}

\subsection{Diffusion waves with periodic forcing and the higher-order obstruction}
\prf{Theorem}{th:class}
Lemma~\ref{lem:formred} gives a common kernel \(K\), and the gap again gives \(\mathcal R=K^\perp\). Let \(P=P_K\) and \(Q=I-P\). The argument in the proof of Theorem~\ref{th:form} places \(Qu\) in the local form class, since it uses only the integrability of \(Au\) and the continuity of \(u\). Lemma~\ref{lem:per}, applied with \(g=Qf\), gives an attracting periodic profile on \(K^\perp\) independent of the initial coefficients.

On \(K\), use \(b,\bar b,b_0\) as in the proof of Theorem~\ref{th:classlow}. Let \(b_1\) be the unique mean-zero periodic primitive of \(b_0\). Since \(I^1 b_0=b_1-b_1(0)\) and \(I^\alpha=I^{\alpha-1}I^1\), the kernel component is
\begin{equation}\label{eq:neutraltwo}
 Pu(t)=Px_0+\frac{t^\alpha}{\Gamma(1+\alpha)}\bar b
              +tPx_1-\frac{t^{\alpha-1}}{\Gamma(\alpha)}b_1(0)
              +I^{\alpha-1}b_1(t).
\end{equation}
The last term has a continuous periodic profile by Lemma~\ref{lem:primitive}. The three exponents satisfy \(\alpha>1>\alpha-1>0\). Successive division by these powers shows that boundedness requires \(\bar b=Px_1=b_1(0)=0\). Once \(PF_0=0\), integration of \(b_1(t)=b_1(0)+\int_0^t b(s)\dd s\) over a period and the zero mean of \(b_1\) give \(b_1(0)=PF_1/T\). Thus the three cancellations are equivalent to \eqref{eq:criteria}.

Conversely these cancellations leave a periodic profile in the kernel, which adds to the one in \(K^\perp\). As below order one, this proves the equivalence with \(S\)-asymptotic periodicity and boundedness. If \(K=\{0\}\), only the common attracting profile remains. Theorem~\ref{th:rigid} characterizes exact repetition. For equilibrium data, subtract the equilibrium and apply the zero-data contraction in \eqref{eq:feedback} on \(K^\perp\) and the explicit equation on \(K\).
\end{proof}

\prf{Example}{ex:neumann}
Here \(D(\Delta_N)=\{v\in H^2(0,\pi):v'(0)=v'(\pi)=0\}\). The scalar factor \(2+\sin t\) stays positive, so the domain is fixed and \(A(t)e=0\). The maximum of \(|\cos t|/(2+\sin t)\) is \(1/\sqrt{3}\), attained at \(\sin t=-1/2\). This is the least possible \(\ell\) in \eqref{eq:variation}, as one sees by testing on any nonconstant Neumann eigenfunction. Since \(T=2\pi\), the strict condition becomes \(\sin(\pi\alpha/2)>\tanh(\pi/(2\sqrt{3}))\), which gives the interval in the statement.

On the constant spatial mode the equation reduces to \(u=I^\alpha f\) for every \(1<\alpha<2\). Both forces have zero mean. The zero-mean primitives are \(\sin(t)e\) and \(-\cos(t)e\), respectively. For the cosine force the initial primitive vanishes. Lemma~\ref{lem:primitive}, with \(\beta=\alpha-1\), gives \(\sin(t-\pi(\alpha-1)/2)e=\cos(t-\pi\alpha/2)e\) as profile. For the sine force, the initial primitive equals \(-e\), so \eqref{eq:neutraltwo} gives the displayed growing term and a bounded remainder. For either force Theorem~\ref{th:rigid} excludes exact or eventual periodicity since the zero initial position is not an equilibrium.
\end{proof}

\prf{Counterexample}{ex:res}
The Dirichlet Laplacian has domain \(H^2(0,\pi)\cap H^1_0(0,\pi)\) and first mode \(e(\xi)=\sqrt{2/\pi}\sin\xi\). Direct integration over \([0,2\pi]\) gives \(F_0=F_1=0\). The path \(u=v e\) solves \eqref{eq:caputo} if \(v=I^\alpha(\cos-v)\); Volterra iteration as in Counterexample~\ref{ex:rotate} gives existence and uniqueness on every finite interval. Projection on each other Dirichlet eigenvector gives a scalar homogeneous equation with zero data, hence zero. For \(\alpha=2\), \(v(t)=t\sin t/2\). For \(\alpha>2\), boundedness would imply that \(\widehat v\) is holomorphic on the right half-plane and
\begin{equation}\label{eq:res}
                  (z^\alpha+1)\widehat v(z)=\frac{z}{z^2+1}
                  \qquad(\Real z>0).
\end{equation}
This identity follows by absolute convergence from the integral equation. At \(z=e^{\ii\pi/\alpha}\) the left side vanishes and the right side is finite and nonzero. This proves unboundedness.
\end{proof}

\section*{Acknowledgements}
Carlos Lizama acknowledges support from ANID--FONDECYT, Chile, grant no.~1260057. This study was financed in part by the Coordena\c{c}\~ao de Aperfei\c{c}oamento de Pessoal de N\'ivel Superior - Brasil (CAPES) - Finance Code 001.

\section*{Declaration of generative AI use}
OpenAI's ChatGPT assisted with the mathematical arguments and with the review of the text and related literature.


\begin{thebibliography}{99}
\fontsize{9.5}{11.5}\selectfont\setlength{\itemsep}{.25ex plus .1ex}

\bibitem{area}
I. Area, J. Losada and J. J. Nieto,
On quasi-periodicity properties of fractional integrals and fractional derivatives of periodic functions,
\emph{Integral Transforms Spec. Funct.} \textbf{27} (2016), 1--16.
\doi{10.1080/10652469.2015.1087400}. Preprint: \href{https://arxiv.org/abs/1507.05567}{arXiv:1507.05567}.

\bibitem{bourdin}
L. Bourdin and R. A. C. Ferreira,
Legendre's necessary condition for fractional Bolza functionals with mixed initial/final constraints,
\emph{J. Optim. Theory Appl.} \textbf{190} (2021), 672--708.
\doi{10.1007/s10957-021-01908-w}.

\bibitem{burton}
T. A. Burton and B. Zhang,
Asymptotically periodic solutions of fractional differential equations,
\emph{Dyn. Contin. Discrete Impuls. Syst. Ser. A Math. Anal.} \textbf{20} (2013), 1--21.

\bibitem{chenchen}
B. Chen and J. Chen,
Global asymptotical \(\omega\)-periodicity of a fractional-order non-autonomous neural networks,
\emph{Neural Networks} \textbf{68} (2015), 78--88.
\doi{10.1016/j.neunet.2015.04.006}.

\bibitem{feckan}
M. Fe\v{c}kan,
Note on periodic and asymptotically periodic solutions of fractional differential equations,
in \emph{Applied Mathematical Analysis: Theory, Methods, and Applications}, H. Dutta and J. F. Peters (eds.),
Stud. Syst. Decis. Control \textbf{177}, Springer, Cham, 2020, 153--185.
\doi{10.1007/978-3-319-99918-0_6}.

\bibitem{gallegos}
J. A. Gallegos and M. A. Duarte-Mermoud,
Boundedness and convergence on fractional order systems,
\emph{J. Comput. Appl. Math.} \textbf{296} (2016), 815--826.
\doi{10.1016/j.cam.2015.11.008}.

\bibitem{gradient}
J. A. Gallegos and M. A. Duarte-Mermoud,
Convergence of fractional adaptive systems using gradient approach,
\emph{ISA Trans.} \textbf{69} (2017), 31--42.
\doi{10.1016/j.isatra.2017.04.021}.

\bibitem{gkmr}
R. Gorenflo, A. A. Kilbas, F. Mainardi and S. V. Rogosin,
\emph{Mittag-Leffler Functions, Related Topics and Applications},
Springer Monographs in Mathematics, Springer, Berlin, 2014.
\doi{10.1007/978-3-662-43930-2}.

\bibitem{haacker}
P.-E. Haacker, R. I. Leine, R. Chaudhary, K. Diethelm, A. Schmidt and S. Hashemishahraki,
Hill-type stability analysis of periodic solutions of fractional-order differential equations,
\emph{Nonlinear Dyn.} \textbf{114} (2026), article 334.
\doi{10.1007/s11071-025-12196-8}.

\bibitem{henriquez}
H. R. Henr\'iquez, M. Pierri and P. T\'aboas,
On \(S\)-asymptotically \(\omega\)-periodic functions on Banach spaces and applications,
\emph{J. Math. Anal. Appl.} \textbf{343} (2008), 1119--1130.
\doi{10.1016/j.jmaa.2008.02.023}.

\bibitem{kaslik}
E. Kaslik and S. Sivasundaram,
Non-existence of periodic solutions in fractional-order dynamical systems and a remarkable difference between integer and fractional-order derivatives of periodic functions,
\emph{Nonlinear Anal. Real World Appl.} \textbf{13} (2012), 1489--1497.
\doi{10.1016/j.nonrwa.2011.11.013}.

\bibitem{kato}
T. Kato,
\emph{Perturbation Theory for Linear Operators},
Classics in Mathematics, Springer, Berlin, 1995.
\doi{10.1007/978-3-642-66282-9}.

\bibitem{keyantuo}
V. Keyantuo and C. Lizama,
A characterization of periodic solutions for time-fractional differential equations in UMD spaces and applications,
\emph{Math. Nachr.} \textbf{284} (2011), 494--506.
\doi{10.1002/mana.200810158}.

\bibitem{kittaneh}
F. Kittaneh,
Some norm inequalities for operators,
\emph{Canad. Math. Bull.} \textbf{42} (1999), 87--96.
\doi{10.4153/CMB-1999-010-6}.

\bibitem{luong}
V. T. Luong, N. D. Huy, N. V. Minh and N. N. Vien,
On asymptotic periodic solutions of fractional differential equations and applications,
\emph{Proc. Amer. Math. Soc.} \textbf{151} (2023), 5299--5312.
\doi{10.1090/proc/16484}.

\bibitem{ma}
Y. Ma, J.-G. Lu, W. Chen and Y. Chen,
Robust stability bounds of uncertain fractional-order systems,
\emph{Fract. Calc. Appl. Anal.} \textbf{17} (2014), 136--153.
\doi{10.2478/s13540-014-0159-3}.

\bibitem{pruss}
J. Pr\"uss,
\emph{Evolutionary Integral Equations and Applications},
Birkh\"auser, Basel, 1993. Reprinted in Modern Birkh\"auser Classics, 2012.
\doi{10.1007/978-3-0348-0499-8}.

\bibitem{renwang}
L. Ren, J. Wang and M. Fe\v{c}kan,
Asymptotically periodic solutions for Caputo type fractional evolution equations,
\emph{Fract. Calc. Appl. Anal.} \textbf{21} (2018), 1294--1312.
\doi{10.1515/fca-2018-0068}.

\bibitem{renoregan}
L. Ren, J. Wang and D. O'Regan,
Asymptotically periodic behavior of solutions of fractional evolution equations of order \(1<\alpha<2\),
\emph{Math. Slovaca} \textbf{69} (2019), 599--610.
\doi{10.1515/ms-2017-0250}.

\bibitem{tavazoei}
M. S. Tavazoei and M. Haeri,
A proof for non existence of periodic solutions in time invariant fractional order systems,
\emph{Automatica} \textbf{45} (2009), 1886--1890.
\doi{10.1016/j.automatica.2009.04.001}.

\bibitem{vz}
V. Vergara and R. Zacher,
Optimal decay estimates for time-fractional and other nonlocal subdiffusion equations via energy methods,
\emph{SIAM J. Math. Anal.} \textbf{47} (2015), 210--239.
\doi{10.1137/130941900}.

\bibitem{yamamoto}
M. Yamamoto,
Decay rates and initial values for time-fractional diffusion-wave equations,
\emph{Ann. Acad. Rom. Sci. Ser. Math. Appl.} \textbf{16} (2024), 77--97.
\doi{10.56082/annalsarscimath.2024.1.77}.

\bibitem{zhangli}
F. Zhang and C. Li,
Stability analysis of fractional differential systems with order lying in \((1,2)\),
\emph{Adv. Difference Equ.} \textbf{2011} (2011), article 213485.
\doi{10.1155/2011/213485}.

\bibitem{zhangchen}
X. Zhang and Y. Chen,
Further remarks on the existence of periodic solutions of linear time varying periodic fractional order systems,
in \emph{Proc. ASME 2017 International Design Engineering Technical Conferences and Computers and Information in Engineering Conference}, vol.~9, ASME, 2017, paper V009T07A032.
\doi{10.1115/DETC2017-67903}.

\end{thebibliography}
\end{document}